\documentclass[10pt,letterpaper,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.3in,textheight=9in,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{29,51,81}
\definecolor{pine}{RGB}{0,99,94}
\definecolor{rust}{RGB}{153,66,21}
\usepackage[colorlinks=true,citecolor=pine,linkcolor=ink,urlcolor=pine,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Linear feedback can miss the sum capacity of a three-user Gaussian multiple-access channel},pdfauthor={Mingchang Liu}}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{signedprop}{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\CF}{C_{\rm FB}}
\newcommand{\CL}{C_{\rm LF}}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Linear feedback for the Gaussian MAC]{Linear feedback can miss the sum capacity of a\\ three-user Gaussian multiple-access channel}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
On a Gaussian multiple-access channel with noiseless feedback, linear
strategies attain the sum capacity at equal powers. They can fall
short for three unequal powers. For unit noise variance and powers $(W,f^2P,g^2P)$,
with $W>12$ and $0<f<g$ fixed, the gain from nonlinear feedback is
of order $P^{-3/4}$ as $P\to\infty$. The gain is $O(P^{-5/6})$ at
$W=12$ and $O(P^{-1})$ for $0<W<12$.
We also determine the sum capacity when the two larger powers coincide.
The linear converse compares output innovations with and without
one sender's private information. In the construction, one sender decodes another's
auxiliary word to restore the correlations needed for the next block.
\end{abstract}
\maketitle

\section{Introduction}

Can three senders transmit more information in total by processing
feedback nonlinearly? With two senders, Ozarow's linear scheme attains
the whole Gaussian feedback capacity region~\cite{Ozarow}. With any
number of senders at equal powers, linear feedback attains the largest
sum of rates~\cite{Kramer,AWKJ,SGK}. We give a family of three unequal
powers for which the answer is yes.

Consider the real multiple-access channel (MAC)
\[
 Y_j=X_{1j}+X_{2j}+X_{3j}+Z_j,
 \qquad Z_j\stackrel{\rm i.i.d.}{\sim}\mathcal N(0,1).
\]
The three messages are independent and uniform. The noise is independent of all
three. Sender $i$ knows its message $M_i$ and $Y^{j-1}$ at use $j$.
The receiver estimates all three messages from $Y^n$. We impose
$n^{-1}\sum_j\E X_{ij}^2\le P_i$ separately for each sender and
require the average probability of a joint decoding error to tend to
zero. Rates are in nats per use. We take the closure of the rate triples
achievable along sequences
of increasing block length and denote the supremum of $R_1+R_2+R_3$ by $\CF$.

For $\CL$ impose the additional requirement
\begin{equation}\label{eq:lf}
 X_{ij}=g_{ij}(M_i)+\sum_{k<j}b_{ijk}Y_k .
\end{equation}
The private waveform $g_i$ is arbitrary, the coefficients are fixed
real numbers and the decoder is unrestricted. This is the class of
\cite[Definition~1]{AWKJ}, since the message point there can be the
entire private waveform. Our upper bounds on both $\CF$ and $\CL$
allow an independent public choice of code before transmission.

\begin{theorem}\label{thm:gap}
Fix $0<f<g$ and $W>0$. Let $D(P)$ be $\CF-\CL$ at powers
$(W,f^2P,g^2P)$. As $P\to\infty$,
\[
 D(P)=\begin{cases}
 O(P^{-1}) & 0<W<12,\\
 O(P^{-5/6}) & W=12,\\
 \Theta(P^{-3/4}) & W>12 .
 \end{cases}
\]
\end{theorem}

Thus for each $W>12$ the sum capacity strictly exceeds
the linear-feedback sum capacity for all sufficiently large $P$.
The distinction between the two growing powers matters. We prove in
Theorem~\ref{thm:equal} of Appendix~\ref{sec:equal} that $\CF(W,Q,Q)=\CL(W,Q,Q)$
whenever
$0<W\le Q$, and give their common value. The first two estimates in
Theorem~\ref{thm:gap} allow a positive gain of smaller order.

The conclusion also depends on which powers grow. Suppose that
$P_i=f_i^2P$ for fixed $0<f_1\le f_2\le f_3$. If
$\sqrt{f_3}<\sqrt{f_1}+\sqrt{f_2}$, the two capacities coincide
for all sufficiently large $P$ by Corollary~\ref{cor:ray}.

\subsection{Size of the gain}

Set $a=\sqrt W$, $J=f+g$, $t=P^{-1/4}$ and let $\ell_*\in(0,1)$ be
the unique solution on the indicated branch,
\begin{equation}\label{eq:weak-opt}
 W=\begin{cases}
 (1-\ell_*^2)/\ell_*^4 & W\le12,\\
 (1-\ell_*^2)/(4\ell_*^6)&W\ge12 .
 \end{cases}
\end{equation}
The branches meet at $\ell_*=1/2$. Put $u_*=\sqrt{1-\ell_*^2}$,
$\lambda_*=J/(\ell_*fg)$ and
\begin{equation}\label{eq:H}
 H=\log(J\sqrt P)+\frac{t^2}{J}\left(a u_*-\frac{1}{2\ell_*}\right),
 \qquad A=\frac{(g-f)\sqrt{\lambda_*}}{2J^2}.
\end{equation}
To attain the leading term, the two strong inputs must be nearly
parallel. After division by their respective power amplitudes, their
small difference carries information that separates the two messages.
The next term accounts for the cost of this difference and the weak
sender's contribution to the common signal. The two feedback classes
differ in how closely the weak input can align with the direction of
the difference. At the optimal second term the limiting projection
on this direction must vanish for $W\le12$. For $W>12$ the bounds
leave room for a nonzero projection.

\begin{theorem}\label{thm:coeff}
Under the hypotheses of Theorem~\ref{thm:gap} with $W>12$, take $H,A$ as
in~\eqref{eq:H}, $t=P^{-1/4}$ and
$\ell=\ell_*$. Define
\[
 \zeta_{\rm LF}=\frac{(1-\ell)(1-2\ell)}{2\ell^2},\qquad
 \zeta_*=\frac{1-4\ell^2}{2\ell^2},\qquad
 \zeta_{\rm out}=\frac{\sqrt{(1-\ell^2)(1-4\ell^2)}}{2\ell^2}.
\]
Then
\begin{align}
 \CL&=H+A\zeta_{\rm LF}t^3+o(t^3),\label{eq:lfexpand}\\
 A\zeta_*&\le\liminf_{P\to\infty}\frac{\CF-H}{t^3}
 \le\limsup_{P\to\infty}\frac{\CF-H}{t^3}
 \le A\zeta_{\rm out}.\label{eq:fbexpand}
\end{align}
\end{theorem}

Since $\zeta_*-\zeta_{\rm LF}=3(1-2\ell)/(2\ell)>0$, these estimates
give both sides of the order assertion. For example, at powers
$(162,81P/4,81P)$ we have $\ell=1/3$, $A=1/81$, and
\[
 \frac1{54}\le\liminf P^{3/4}D(P)
 \le\limsup P^{3/4}D(P)\le\frac{\sqrt{10}-1}{81}.
\]
Figure~\ref{fig:coef} shows how the interval changes with $W$.
\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=8cm,y=3.6cm,font=\small]
\fill[ink!7] (0,1)--(1,1)--plot[domain=90:0,samples=100]
 ({sin(\x)},{cos(\x)/sqrt(1-.25*sin(\x)^2)})--cycle;
\fill[pine!11] plot[domain=0:90,samples=100]
 ({sin(\x)},{cos(\x)/sqrt(1-.25*sin(\x)^2)})
 --plot[domain=90:0,samples=100]
 ({sin(\x)},{tan(45-\x/2)*sqrt((2-sin(\x))/(2+sin(\x)))})--cycle;
\draw[thin] (0,1)--(0,0)--(1,0)--(1,1);
\draw[ink,dashed,thick] (0,1)--(1,1);
\draw[pine,very thick] plot[domain=0:90,samples=141]
 ({sin(\x)},{cos(\x)/sqrt(1-.25*sin(\x)^2)});
\draw[rust,thick,dash dot] plot[domain=0:90,samples=141]
 ({sin(\x)},{tan(45-\x/2)*sqrt((2-sin(\x))/(2+sin(\x)))});
\foreach \x/\t in {0/0,.3333/{1/6},.5/{1/4},.6667/{1/3},1/{1/2}}
 \draw (\x,0)--++(0,-.02) node[below] {$\t$};
\foreach \x/\t in {0/\infty,.3333/11340,.5/960,.6667/162,1/12}
 \draw (\x,1)--++(0,.02) node[above] {$\t$};
\foreach \y/\t in {.5/{1/2},1/1}
 \draw (0,\y)--++(-.012,0) node[left] {$\t$};
\node[anchor=west] at (1.048,-.08) {$\ell_*$};
\node[anchor=west] at (1.048,1.09) {$W$};
\draw[black!55,thin,dotted] (.66667,0)--(.66667,1);
\fill[pine] (.66667,.790569) circle(1.65pt);
\fill[rust] (.66667,.316228) circle(1.65pt);
\node[ink] at (.872,.86) {open};
\node[pine!70!black] at (.463,.704) {proved gain};
\draw[ink,thin] (1,1)--(1.046,.90)
 node[right] {upper bound $1$};
\draw[pine,thin] (.82,.62757)--(1.046,.62757)
 node[right] {construction $\zeta_*/\zeta_{\rm out}$};
\draw[rust,thin] (.82,.20343)--(1.046,.20343)
 node[right] {linear $\zeta_{\rm LF}/\zeta_{\rm out}$};
\end{tikzpicture}
\caption{Coefficients in~\eqref{eq:lfexpand}--\eqref{eq:fbexpand} as
fractions of the upper bound $A\zeta_{\rm out}$. The gap between the
curves is the guaranteed improvement. The band above the solid curve
is the remaining uncertainty. The dots mark $W=162$.
Endpoint values are limits.}
\label{fig:coef}
\end{figure}

There is a regime in which these bounds determine a constant.
For $f=1$, $g=r>1$, write $D_W(P)$ to display the weak power.
Then
\begin{equation}\label{eq:iter}
 \lim_{W\to\infty}\liminf_{P\to\infty}
 \frac{P^{3/4}D_W(P)}{(4W)^{1/4}}
 =\lim_{W\to\infty}\limsup_{P\to\infty}
 \frac{P^{3/4}D_W(P)}{(4W)^{1/4}}
 =\frac{3(r-1)\sqrt{1+1/r}}{4(1+r)^2}.
\end{equation}
Indeed $\zeta_{\rm out}-\zeta_*=O(1)$ as $\ell\downarrow0$, whereas
$\zeta_*-\zeta_{\rm LF}\sim3/(2\ell)$ and $(4W)^{1/4}\sim\ell^{-3/2}$.
The inner limits in~\eqref{eq:iter} hold $W$ fixed. A joint limit would require
estimates uniform in $W$.

\subsection{Earlier results and method}

Kramer introduced Fourier modulation for this problem~\cite{Kramer}.
Ardestanizadeh, Wigger, Kim and Javidi determined the linear-feedback
sum capacity at equal powers~\cite{AWKJ}. Sula, Gastpar and Kramer
proved the matching unrestricted converse~\cite{SGK}. Their
Example~1 considers the powers $(1,4,9)$, where a particular
modulation falls short of an outer bound. Under asymmetric power constraints,
other modulation
frequencies can improve on equally spaced ones~\cite[Sec.~V]{SGK}. To distinguish
the two
capacities one must put an achievable sum above an upper bound for
every code of the form~\eqref{eq:lf}. Our argument does this for
a different family of powers. It leaves the comparison at $(1,4,9)$
undecided.

Hekstra and Willems~\cite{HW} introduced dependence balance for two-way
channels. For the Gaussian MAC with feedback, see the bounds of
Kramer and Gastpar~\cite{KG} and Boostanpour and Abed Hodtani~\cite{BH}.
Gohari and Kramer~\cite[Remark~20]{GK} ask about attaining capacity
points for asymmetric power constraints by varying the fractional partition in a
dependence-balance bound. In Appendix~\ref{sec:equal} we give such
a partition for a range of powers $(W,Q,Q)$. When $W$ is small relative to $Q$, we
need the bound on the
weak sender's rate obtained by revealing both strong senders.
Its weight in the partition vanishes at the transition between
the two formulas in Theorem~\ref{thm:equal}. Mergen's
preprint summary~\cite{Mergen} reports equality for certain weights
$(1,\lambda,\lambda)$ at equal powers. In our main theorems all
rates enter with weight one.

Section~\ref{sec:cuts} locates the first term at which feedback
strategies can differ. For linear codes we compare two prediction errors,
one based on past outputs and the other based also on one sender's
private data. Causality makes their cross-covariance matrix triangular.
Section~\ref{sec:linear} converts that time ordering into
a bound on a Fourier coefficient. A matching real linear code follows
from the disk construction in Appendix~\ref{sec:disk}.

The nonlinear code uses the output twice. It lets one strong sender
decode an auxiliary word chosen by the other, and lets all three
senders prepare the state for the next block. Section~\ref{sec:word}
gives the information inequalities for doing both at once.
Section~\ref{sec:lift} reduces the choice of the state to a system
of covariance equations. Section~\ref{sec:angular} solves the system
near a limiting configuration in which some coordinates become
redundant. Every use of the coding lemma occurs at a nonsingular state.

\section{The three relevant projections}\label{sec:cuts}

This section uses no linearity assumption on the encoders. We derive
the upper bound in~\eqref{eq:fbexpand} and the two estimates at
$W\le12$. Then we exhibit a matching linear code for the first two
terms and compute the next term of its rate.

\subsection{A common Gram matrix}

At fixed powers take a reliable sequence of codes. In the inner product
$n^{-1}\sum_j\E[X_jY_j]$ represent the three inputs divided by their
power amplitudes by vectors $T_i$ of norm at most one. We pass to a
subsequence on which their Gram matrix converges and use the same
notation for the limiting vectors. Put $m=\sqrt P=t^{-2}$. For every
set $S$ of revealed senders and all real $\beta_i$,
\begin{equation}\label{eq:cut}
 \exp\left(2\sum_{i\notin S}R_i\right)
 \le 1+\left\|aT_1+fmT_2+gmT_3-\sum_{i\in S}\beta_iT_i\right\|^2 .
\end{equation}
Indeed, given their messages and the output past, the receiver can
reconstruct the current inputs of the revealed senders. Subtract the
indicated predictor in each term of the entropy chain rule, drop
conditioning, apply the Gaussian entropy bound and average by Jensen's
inequality. Given all messages, the remaining entropy per use is the
noise entropy by causality. Fano's inequality gives~\eqref{eq:cut}.
Independent random seeds may be given to the receiver. Taking the
Gram limit with fixed predictors also covers singular matrices.

Write $R=\sum_iR_i$. For the upper estimates restrict attention to
$R\ge H-Ct^3$ for a fixed $C>0$. Smaller sums satisfy the desired bounds immediately,
and~\eqref{eq:linlower} below supplies sums in this range.
Define
\[
 \ell=e^{-R_1},\quad T_0=(fT_2+gT_3)/J,\quad r=\langle T_1,T_0\rangle,
 \qquad \delta_i=1-\|T_i\|^2,\quad D=\|T_2-T_3\|^2.
\]
Here $D$ denotes the squared distance between the strong inputs.
All error bounds here are uniform over these codes at fixed $W,f,g,C$.
The weak singleton cut gives $\ell\ge(1+W)^{-1/2}$. The total cut
and the identity
\[
 1-\|T_0\|^2=\frac{f\delta_2+g\delta_3}J+\frac{fg}{J^2}D
\]
give $D,\delta_2,\delta_3=O(t^2)$. Revealing sender 1 and subtracting
$(a+Jmr)T_1$ gives $r^2\le1-\ell^2+O(t^2)$.
Revealing sender 2 or 3 and subtracting $JmT_i$ gives
\[
 e^{2(R-R_2)}\le1+\|aT_1-gm(T_2-T_3)\|^2,\qquad
 e^{2(R-R_3)}\le1+\|aT_1+fm(T_2-T_3)\|^2.
\]
The geometric mean on the left is $e^R/\ell\asymp t^{-2}$, so
$\lambda=D/t^2$ stays bounded away from zero. It is bounded above
since $D=O(t^2)$. Define the unit
difference $B=(T_2-T_3)/\sqrt D$ and put $w=\langle T_1,B\rangle$.
Expanding the geometric mean on the right and the total cut yields
\begin{align}
 fg\lambda+a(g-f)w\sqrt\lambda\,t&\ge J/\ell-O(t^2),\label{eq:pair}\\
 R-\log(Jm)&\le\frac{t^2}{J}\left(ar-\frac{fg\lambda}{2J}
       -\frac{f\delta_2+g\delta_3}{2t^2}\right)+O(t^4).\label{eq:total}
\end{align}
The two directions $T_0,B$ are almost orthogonal, since
$\langle T_0,B\rangle=O(t)$ by the norm deficits. Predicting $T_1$
by $rT_0+wB$ in the weak singleton cut gives
\begin{equation}\label{eq:single}
 \ell^{-2}-1\le W\{1-r^2-w^2+O(t)|w|\}.
\end{equation}

\subsection{Where the branches meet}

The three estimates~\eqref{eq:pair}--\eqref{eq:single} give
\[
 J(R-\log(Jm))/t^2\le\min\{h_1(\ell),h_2(\ell)\}+O(\sqrt t),
\]
where
\[
 h_1(\ell)=a\sqrt{1-\ell^2}-\frac1{2\ell},\qquad
 h_2(\ell)=a\sqrt{1-(\ell^{-2}-1)/W}-\frac1{2\ell}.
\]
This estimate is uniform up to both endpoints. Indeed
$r^2\le1-\ell^2+O(t^2)$ costs at most $O(t)$ on taking square roots,
and the $O(t)|w|$ term in~\eqref{eq:single} costs at most $O(\sqrt t)$.

The second function increases. The first is strictly concave.
At their interior crossing $W=(1-\ell^2)/\ell^4$ the derivative of
$h_1$ is $(1-2\ell)/(2\ell^2)$. Thus the minimum is maximized
uniquely at the crossing for $W\le12$, and at the stationary point
of $h_1$ for $W>12$. This gives precisely $\ell_*$ in~\eqref{eq:weak-opt}.
Consequently every sequence under consideration satisfies
\[
 \ell\to\ell_*,\quad r\to u_*,\quad \lambda\to\lambda_*,\qquad
 |w|\le\sqrt{\ell_*^2-(\ell_*^{-2}-1)/W}+o(1).
\]
For $W>12$ use $r\le\sqrt{1-\ell^2}+O(t^2)$ near $\ell_*$,
and substitute~\eqref{eq:pair} into~\eqref{eq:total}. We get
\begin{equation}\label{eq:wprice}
 (R-H)/t^3\le Aaw+o(1)\le A\zeta_{\rm out}+o(1).
\end{equation}
The first inequality shows exactly what an improvement in the
projection estimate would buy.

For $W<12$, a convex combination of the two branches with strictly
positive weights has zero derivative at the crossing. Both branches
are concave there. By the tangent inequality for the square root,
\eqref{eq:single} subtracts at least $c w^2-O(t)|w|$ from the
second branch for some $c>0$. The error in the first is $O(t^2)$.
Taking the combination and absorbing the linear terms in $|w|$
from both~\eqref{eq:pair} and~\eqref{eq:single} gives $R\le H+O(t^4)$.

At $W=12$ put $y=\ell-\ell_*$. After subtraction of $h_1(\ell_*)$,
the two bounds for $ar-1/(2\ell)$ are
$-c y^2+O(t^2)$ and $C|y|-c w^2+O(t^2)$ with positive constants. In the second
estimate we used
$O(t)|w|\le c_0 w^2+O(t^2)$ with $c_0$ smaller than the original
quadratic penalty. Splitting at $|y|=cw^2/(2C)$ bounds their minimum by
$-c'w^4+O(t^2)$. The maximum of $-c'w^4+O(t)|w|$ is $O(t^{4/3})$.
Hence $R\le H+O(t^{10/3})$.

\subsection{A code on the linear boundary}

We use Lemma~\ref{lem:disk} in Appendix~\ref{sec:disk}. Set
$s_1=\ell$, $s_i=t H_i$ for $i=2,3$, $\sigma=\prod s_i$,
$u_i=\sqrt{1-s_i^2}$, $d_i=\sigma\sqrt{P_i}/u_i$,
$\alpha_i=d_i s_i$ and $c=1-\sum_i d_i$. The lemma gives rates $-\log s_i$ if
\[
 \sum_i d_i(1-s_i^2)=1-\sigma^2,\qquad
 c+\sigma+\sum_{j\ne i}\alpha_j-\alpha_i\ge0
 \quad(i=1,2,3).
\]
The first equation below imposes this identity. The second lets us vary
the difference between the strong senders' contributions so that the
leading term of the smallest slack vanishes. We solve
\begin{equation}\label{eq:contact}
 t^2/\sigma-t^2\sigma=t^2a u_1+f u_2+g u_3,\qquad
 \alpha_3-\alpha_2=\zeta t^2/J .
\end{equation}
Dividing the second equation by $t$ gives an analytic system at $t=0$
for $\ell$ near $\ell_*$ and bounded $\zeta$. The limiting equations
$1/(\ell H_2 H_3)=J$ and $f H_2=g H_3$ have independent gradients.
Writing $\lambda_0(\ell)=J/(\ell fg)$, the implicit function theorem gives
\[
 H_2=\frac{g\sqrt{\lambda_0(\ell)}}{J}-\frac{\zeta t}{2f}+O(t^2),\qquad
 H_3=\frac{f\sqrt{\lambda_0(\ell)}}{J}+\frac{\zeta t}{2g}+O(t^2).
\]
Substitution into the first equation gives
\begin{equation}\label{eq:linlower}
 -\log\sigma=\log(Jm)+h_1(\ell)t^2/J+
 \frac{(g-f)\sqrt{\lambda_0(\ell)}}{2J^2}\zeta\,t^3+O(t^4).
\end{equation}
The same equation ensures $\sum_i d_i(1-s_i^2)=1-\sigma^2$.
Of the three slacks in Lemma~\ref{lem:disk},
$c+\alpha_2+\alpha_3-\alpha_1+\sigma$ has a positive leading term
of order $t$. Since $c=\sigma^2-\sum_i d_i s_i^2$, the other two are
\begin{align*}
 c+\alpha_1+\sigma\pm(\alpha_3-\alpha_2)
 &=\frac{t^2}J\left\{(1-\ell)\left(\frac{\ell a}{\sqrt{1-\ell^2}}
             -\frac1\ell\right)\pm\zeta\right\}+O(t^3).
\end{align*}
For $W>12$ take $\ell=\ell_*$ and $\zeta=\zeta_{\rm LF}-C t$.
The term before $\pm\zeta$ in braces is $\zeta_{\rm LF}>0$, so a
sufficiently large fixed $C$ makes both slacks positive.
For $W\le12$ take $\zeta=0$ and $\ell=\ell_*+Ct^2$.
At fixed $\ell$ the solutions $H_i$ are then even in $t$, improving
the last error to $O(t^4)$. The term in braces has a simple zero with
positive derivative at $\ell_*$. Again a large fixed $C$ suffices.
Thus~\eqref{eq:linlower} is achievable in the closure. This proves
Theorem~\ref{thm:gap} for $W\le12$ and the lower estimate
in~\eqref{eq:lfexpand} for $W>12$.

\section{Causality and the linear upper bound}\label{sec:linear}

We prove that for fixed $W>12$ and $0<f<g$,
\begin{equation}\label{lin:claim}
 \limsup_{t\downarrow0}\frac{\CL-H}{t^3}\le A\zeta_{\rm LF}.
\end{equation}
The bounds in~\eqref{eq:cut} lose the time order of the observations. To retain it,
compare each output innovation with the innovation seen by a receiver
who also knows one sender's private data. The cross-covariance matrices
are triangular. We first make them nearly orthogonal. Their powers then
give a family of tests in which the second power has a prescribed,
nonzero contribution.

\subsection{A Gaussian reduction with diagonal final precision}

In a Gaussian block the private waveforms are $G_i S_i$, with independent
standard Gaussian vectors $S_i$ of total dimension $d$. Write $S$ for
their concatenation, $G=[G_1\ G_2\ G_3]$ and $G^*$ for its transpose.
Put
\[
 \mathcal I(B)=\tfrac12\log\det\Big(I+\sum_{i\in B}G_iG_i^*\Big),
 \qquad B\subseteq\{1,2,3\}.
\]
Removing the feedback terms is a unit lower triangular transformation
of the output. Thus $\mathcal I(B)$ is the information the output gives
about $S_B$ conditional on the complementary seeds, and $I+G^*G$ is
the posterior precision of all seeds given all outputs. We can always
subtract from each transmitted symbol its prediction from the past
outputs. This lowers power and preserves every output prefix up to an
invertible triangular change.

\begin{lemma}\label{lin:block}
At fixed positive power limits, for each $\varepsilon>0$ there is a
Gaussian block of length $n$ satisfying those limits with $d/n<\varepsilon$,
$I+G^*G$ diagonal and $\mathcal I(\{1,2,3\})/n\ge\CL-\varepsilon$.
\end{lemma}

\begin{proof}
Start with Gaussian replacement as in \cite[Lemma~1]{AWKJ}.
Center the private waveforms and replace them by independent Gaussians
with the same covariances. Linearity preserves the centered input
powers. After removal of the feedback terms the output is the sum
of the waveforms and independent noise. The Gaussian maximum-entropy bound
and Fano's inequality give the required upper approximation to the
reliable sum. Private randomization can be included in the waveforms.
For an independent public choice of code, condition on the choice.
Finite equally weighted samples approximate the expected three powers
and log determinant simultaneously by the law of large numbers
(the output energy bound gives integrability). Concatenate independent
blocks at the sampled choices. Silent rows absorb arbitrarily small
power excesses with arbitrarily small fractional loss. We next modify
this block twice, first to make all information increments nearly
additive and then to obtain exact additivity.

\emph{Recycling one seed at a time.}
As in Schalkwijk--Kailath coding~\cite{SK}, we transmit successive
estimation errors. Discard private directions in the kernels of the $G_i$.
Fix $i$ and rotate its coordinates so that
\[
 D=\big(I+G_i^*V^{-1}G_i\big)^{1/2},\qquad
 V=I+\sum_{j\ne i}G_jG_j^*,
\]
is diagonal. Its entries exceed one. Repeat the block $b$ times,
using fresh seeds for the others and
$D(S_i-\E[S_i\mid Y^n])$ as sender $i$'s next seed. This estimate
uses the output of the current copy alone. The error covariance is $D^{-2}$,
so the new seed is standard Gaussian independent of the past outputs.
Every copy preserves the powers and total information per use.
With the public observations held fixed, the raw matrix of sender $i$
in copy $v$, starting at zero, is $G_iD^v$. The first copy retains
all columns of $G_i$ and the other senders' matrices repeat in
diagonal blocks. Thus each private matrix retains full column rank.

The increments of $\mathcal I$ on adding $i$ decrease with the set
to which it is added, by the determinant lemma and inversion order.
In the repeated block the smallest increment is $b\log\det D$,
by summing $D^v(D^2-I)D^v$ over $0\le v<b$. The largest is
\[
 \tfrac12\log\det\Big(I+\sum_{v=0}^{b-1}D^vG_i^*G_iD^v\Big)
       =b\log\det D+O(1),
\]
since conjugation by $D^{-b}$ gives a positive definite limit.
The bounded error here depends on the block being repeated.
Thus all increments for $i$ agree to arbitrary accuracy per use.
Values on sets omitting $i$ simply multiply by $b$. In any earlier
sender's increment involving $i$, remove $i$ from both sets and
incur at most the spread just bounded. Repeat for all three senders,
choosing each repetition count large for the preceding fixed block.
Each seed dimension per use becomes arbitrarily small and cannot
increase at a later step. Each $I(S_i;Y^n)$ is the increment on adding
$i$ last, so their sum now differs from the total by arbitrarily
little per use.

\emph{Reset and completion.}
Full column rank gives $\Cov(S_i\mid Y^n)\prec I$ for every nonempty
block. Rotate each seed separately so this covariance is $B_i^{-2}$
with $B_i\succ I$ diagonal. Then $I(S_i;Y^n)=\log\det B_i$,
with empty blocks contributing zero.
Append one use per coordinate, with its sender alone transmitting that
coordinate of the posterior error multiplied by $B_i$. Each costs
one unit of energy. Subtracting the new output leaves minus the
fresh noise as the seed coordinate for the next period. These new
seeds are mutually independent. Although correlated with the reset outputs, they
are standard
normal unconditionally. The next period ignores the old outputs,
so its power calculation uses just this marginal law. The fractional cost of the
extra uses, including silence
to meet each cap, tends to zero with $d/n$.

Fix this period, with raw matrix $G'$ and $B=\operatorname{diag}(B_i)$.
Write $S^{(v)}$ for the seed of period $v$ and $\widehat S^{(v)}$
for its estimate before reset. The update is
\[
 S^{(v+1)}=B(S^{(v)}-\widehat S^{(v)})-Y_{\rm reset}^{(v)} .
\]
With the outputs fixed, the last two terms involving observations
are fixed as well. Thus the coefficient of $S^{(0)}$ in $S^{(v)}$
is $B^v$, even though each new seed equals minus the reset noise.
The raw matrices $G'B^v$ over $b$ periods give final precision $B^b L_b B^b$, where
\[
 L_b=B^{-2b}+\sum_{j=1}^b B^{-j}(G')^*G'B^{-j},
 \qquad I\preceq L_b\preceq cI.
\]
The last reset rows give the lower bound and geometric convergence gives
$c$ independent of $b$. Append the rows of $(cI-L_b)^{1/2}B^b$,
each sender using its own columns and subtracting the public prediction.
The scaled seed $B^b S$ has posterior covariance $L_b^{-1}\preceq I$, so
sender $i$ spends at most $c\dim S_i$ additional energy. A bounded
number of silent rows suffices. The precision is now $cB^{2b}$.
Letting $b$ grow gives information per use tending to
$\sum_i\log\det B_i$ divided by the period length, with vanishing
seed dimension per use. Choosing the first-stage errors small enough
proves the lemma.
\end{proof}

\subsection{The cost of departing from the innovations}

Take the blocks of Lemma~\ref{lin:block} with $\varepsilon=t^{100}$,
subtracting all public predictions. Diagonality gives
$\mathcal I(B)/n=\sum_{i\in B}R_i$ with
$R_i=I(S_i;Y^n)/n$. These numbers satisfy~\eqref{eq:cut} by the same
conditioning argument as for rates. Since $\CL\le R+t^{100}$, to prove \eqref{lin:claim}
it suffices to take sequences with $R=\sum R_i\ge H-O(t^3)$.
Set
\[
 (p_1,p_2,p_3)=(a,f/t^2,g/t^2),\quad
 s_i=e^{-R_i},\quad u_i=\sqrt{1-s_i^2},\quad
 \ell=s_1,\quad \sigma=e^{-R}.
\]
By \eqref{eq:pair} and \eqref{eq:total},
$\lambda=\lambda_0(\ell)+O(t)$ with $\lambda_0(\ell)=J/(\ell fg)$.
Indeed $r\le\sqrt{1-\ell^2}+O(t^2)$ and
$h_1(\ell)=a\sqrt{1-\ell^2}-1/(2\ell)$ is maximal at $\ell_*$.
In fact~\eqref{eq:total} then gives $fg\lambda\le J/\ell+O(t)$,
and~\eqref{eq:pair} gives the reverse bound up to $O(t)$.
Writing $s_i=tH_i$ for $i=2,3$, the individual pair cuts give
$JH_2\le g\sqrt{\lambda_0(\ell)}+O(t)$ and
$JH_3\le f\sqrt{\lambda_0(\ell)}+O(t)$. Both hold to equality within
$O(t)$ since $H_2H_3=1/(J\ell)+O(t^2)$.

We shall need the first correction to the difference of the two strong
senders' contributions. Put
\[
 d_i=\frac{\sigma p_i}{u_i},\quad \alpha_i=d_i s_i,\quad
 \eta=\frac{J(\alpha_3-\alpha_2)}{t^2},\quad
 b_*=\frac{fg\sqrt{\lambda_*}}{J},\quad \chi=JA.
\]
Then $\eta t=gH_3-fH_2+O(t^2)=O(t)$. Solving this difference
and the product above gives
\[
 H_2=\frac{g\sqrt{\lambda_0(\ell)}}J-\frac{\eta t}{2f}+O(t^2),
 \qquad H_3=\frac{f\sqrt{\lambda_0(\ell)}}J+\frac{\eta t}{2g}+O(t^2).
\]
Consequently $\sum_i p_i u_i=J/t^2+h_1(\ell)+\chi\eta t+o(t)$,
using $\ell\to\ell_*$.

Represent Gaussian arrays by matrices of coefficients in the $n+d$
standard normal coordinates of seeds and noises. Write
$\tau=n^{-1}\operatorname{tr}$, $\langle U,V\rangle=\tau(UV^*)$,
$\|U\|_2^2=\langle U,U\rangle$. A bar denotes the average over rows.
Let $J_0$ be the output innovations normalized to unit variance, and
$J_i$ the corresponding array given also the full seed $S_i$.
Each array has orthonormal rows. With $\nu,v_i$ the respective
innovation variances before normalization, put $\xi_i=\sqrt{v_i/\nu}$.
Gaussian conditioning gives
\[
 \overline{\log\sqrt\nu}=R,\qquad
 \overline{\log\xi_i}=\log s_i,\qquad \bar\xi_i\ge s_i .
\]
Row by row, $J_i$ has inner product $\xi_i$ with $J_0$ and zero
with the input $X_i$. Put $D_i=u_i X_i/p_i-J_0+s_iJ_i$.
The slack $\Delta=\sum_i p_i u_i-2\sinh R$ satisfies
\begin{equation}\label{lin:slack}
 \Delta\ge\sum_i\frac{p_i}{2u_i}
  \big(\|D_i\|_2^2+2s_i(\bar\xi_i-s_i)\big)\ge0 .
\end{equation}
Indeed expand the squares, use $\|X_i\|_2\le p_i$ and observe that
$\sum_i\langle X_i,J_0\rangle=\overline{\sqrt\nu-1/\sqrt\nu}
\ge 2\sinh R$ by convexity on nonnegative log amplitudes.
Since $R=H+O(t^3)$ by Section~\ref{sec:cuts},
\begin{equation}\label{lin:cost}
 \Delta=O(t),\qquad
 J(R-H)/t^3\le\chi\eta-\Delta/t+o(1).
\end{equation}
For $i=2,3$ we obtain $\|D_i\|_2=O(t^{3/2})$ and
$b_i=(\bar\xi_i-s_i)/t^2=O(1)$, with $b_i\ge0$.
Also $\|D_1\|_2=O(\sqrt t)$. Taking inner products row by row with
$J_i$ bounds the root mean square of $\xi_i-s_i$ by $\|D_i\|_2$.

\subsection{Triangular matrices}

Let $Z$ be the noise array. Introduce
\[
 C_i=J_0J_i^*,\quad F_i=J_0 X_i^*,\quad V=J_0 Z^*,\quad
 N=\operatorname{diag}(\sqrt\nu),\quad
 E_i=\sigma F_i-d_i(I-s_iC_i)=d_i J_0D_i^*.
\]
All these matrices are lower triangular. Indeed each $X_i$ has
zero prediction from earlier outputs, and the same is true of $J_i$
and $Z$. The contractions $C_i,V$ have diagonals $\xi_i,1/\sqrt\nu$.
Let $U_i$ be an orthogonal polar factor of $C_i$. The two row spaces
defining $C_i$ have codimension $d$, so at most $d$ singular values
are below one. In particular $\|C_i-U_i\|_2\le\sqrt{d/n}$.

Write $\operatorname{tril}$ for the lower triangle including the diagonal.
We claim
\begin{equation}\label{lin:tril}
 \operatorname{tril}(C_i^*E_i)
  =-d_i\operatorname{diag}(\xi_i-s_i)+o_2(t^{10}),
\end{equation}
where the subscript denotes the norm $\|\cdot\|_2$.
Indeed $X_iJ_i^*$ vanishes on and above the diagonal, by conditioning
on $S_i$ and the past. Inserting $J_0^*J_0$ between these factors
gives $F_i^*C_i$. The cost in squared norm is at most the mean error
variance in predicting $X_i$ from the full output, namely
\[
 n^{-1}\operatorname{tr}\big[G_i(I+G_i^*G_i)^{-1}G_i^*\big]
 \le d/n
\]
by diagonal final precision. Now expand $C_i^*E_i$ and use
$C_i^*C_i=I+O_2(\sqrt{d/n})$. We may replace $C_i^*$ by $U_i^*$
when pairing \eqref{lin:tril} with lower triangular matrices of
bounded operator norm, by Cauchy--Schwarz.

Write $e_i=E_i/t^{3/2}$ for $i=2,3$. These have bounded $\|\cdot\|_2$
and $E_1=O_2(t^{5/2})$. Contractivity of $J_0$ in
\eqref{lin:slack} gives
\begin{equation}\label{lin:price}
 \Delta/t\ge\frac{J^2}{2f}\|e_2\|_2^2+\frac{J^2}{2g}\|e_3\|_2^2
                +b_*(b_2+b_3)+o(1).
\end{equation}
The identity $\sum F_i=N-V$ gives the matrix equation
\begin{equation}\label{lin:sum}
 \sum_i\alpha_i U_i=\sum_i E_i-(\sigma N-I)-cI+\sigma V+o_2(t^{10}),
 \qquad c=1-\sum_i d_i=O(t^2).
\end{equation}
Its diagonal gives $\|\sigma N-I\|_2=O(t^{3/2})$, since the
strong diagonals $\xi_2,\xi_3$ are $O(t)$ in root mean square.
As $J\alpha_2/t\to b_*>0$ and $\alpha_3-\alpha_2=O(t^2)$, the two
strong polar factors nearly cancel. Set
\[
 F=U_3,\quad K=(U_2+F)/\sqrt t,\quad D=F^*K,\quad
 Q=V-hU_1,\qquad h=\frac{a\ell_*}{u_*}=\frac1{2\ell_*^2}.
\]
Here $\|K\|_2=O(1)$ by \eqref{lin:sum}. Orthogonality gives
\begin{equation}\label{lin:skew}
 D+D^*=\sqrt t\,K^*K .
\end{equation}
Pair \eqref{lin:sum} with $F$ and multiply by $J/t^2$.
The diagonal errors disappear since $\|\operatorname{diag}F\|_2=O(t)$.
Use $J\alpha_1/t^2\to h$, $J\sigma/t^2\to1$,
$\tau D=\sqrt t\,\|K\|_2^2/2$ and, in the $E_2$ term,
$F^*=-U_2^*+\sqrt t\,K^*$. Equation \eqref{lin:tril} now yields
\[
 \eta=\tau(Q^*F)-\tfrac{b_*}{2}\|K\|_2^2
       +J\tau(e_2^*K)+fb_2-gb_3+o(1).
\]
In \eqref{lin:cost} and \eqref{lin:price}, the $b_i$ terms therefore
have nonpositive net coefficients, since $\chi f/b_*=(g-f)/(2g)<1$.
Completing the square in $e_2$ gives
\begin{equation}\label{lin:target}
 J(R-H)/t^3\le\chi\tau(Q^*F)
     +\tfrac{\chi}{2}(\chi f-b_*)\|K\|_2^2+o(1)
 \le\chi\tau(Q^*F)+o(1).
\end{equation}

\subsection{Controlling concentration}

To bound the first moment $\tau(Q^*F)$ we will compute the higher
moments. The error $K$ need not have bounded operator norm. We show
that a small triangular change removes it. Below, a bounded test is
any matrix with uniformly bounded operator norm, possibly depending
on the block.

First $\tau(M^*D)=o(1)$ for every strictly lower triangular bounded
test $M$. Multiply \eqref{lin:sum} on the left by $F^*$, divide by
$t^{3/2}$ and pair with $M$. The left side gives
$(\alpha_2/t)\tau(M^*D)+o(1)$. On the right,
$C_3^*(\sigma N-I)$ is upper triangular and $F-C_3$ is negligible.
Equation \eqref{lin:tril} handles $F^*e_3$ and $-U_2^*e_2$.
The remaining $\sqrt t\,K^*e_2$ pairs to $o(1)$ by Cauchy--Schwarz.
By \eqref{lin:skew} the conclusion extends to upper triangular
bounded tests, including the diagonal.

For a real square matrix $L$, take $M_\epsilon(L)$ lower
triangular with positive diagonal and
$M_\epsilon(L)M_\epsilon(L)^*=(I+\epsilon L^*L)^{-1}$.
Then $M=M_\epsilon(L)$ satisfies $\|M\|_{\rm op}\le1$,
$\|LM\|_{\rm op}\le\epsilon^{-1/2}$ and
\begin{equation}\label{lin:chol}
 \|I-M\|_2^2\le 2(1-\tau M)\le n^{-1}\log\det(I+\epsilon L^*L)
 \le\epsilon\|L\|_2^2
\end{equation}
by the scalar logarithm inequality on the diagonal of $M$.

For a general bounded test $T$, its lower triangle $L$ satisfies
$\operatorname{tril}(L^*L)=\operatorname{tril}(L^*T)$, so
$\|L^*L\|_2^2\le2\|T\|_{\rm op}^2\|L\|_2^2$.
Hence $LM_\epsilon(L)$ is a bounded lower triangular test at fixed
$\epsilon$, and
\[
 \|L(I-M)\|_2^2\le\|L^*L\|_2\|(I-M)(I-M)^*\|_2=O(\sqrt\epsilon).
\]
The diagonal of $LM$ is bounded, so its pairing with $D$ also vanishes
in the limit. For the strict upper triangle $U=T-L$, apply the same
construction to $U^*$, the lower triangle of $T^*-\diag(T^*)$.
Then $(U^*M_\epsilon(U^*))^*$ is a bounded upper triangular test with
the same approximation estimate. We never need an operator norm
bound on $U$ itself. As $\|D\|_2=O(1)$, taking
$t\to0$ and then $\epsilon\downarrow0$ proves $\tau(T^*D)=o(1)$
for every bounded test. The same holds for $K=FD$.

Finally take $M_\epsilon=M_\epsilon(K)$. The test
$K M_\epsilon M_\epsilon^*$ is bounded for fixed $\epsilon>0$.
Pairing it with $K$ gives
\begin{equation}\label{lin:smooth}
 \|KM_\epsilon\|_2=o(1),\qquad
 \|I-M_\epsilon\|_2=O(\sqrt\epsilon)
\end{equation}
by \eqref{lin:chol}.

\subsection{The second harmonic}

For a lower triangular bounded test $M$ set $L=MF$.
Pair \eqref{lin:sum} with $FL$ and multiply by $J/t^2$.
The term $\eta\tau L$ tends to zero. In testing $F^*E_i$ against
$L$ we can replace $L$ by $MC_3$. Its diagonal has root mean
square $O(t)$, so the strong diagonal errors in \eqref{lin:tril}
contribute $O(t^{5/2})$ before scaling. This estimate also applies
to $\sigma N-I$ tested against $C_3MC_3$. Thus only the
$\sqrt t\,K^*E_2$ part of $F^*E_2$ survives from the errors.
The resulting identity is
\[
 \tau(Q^*FMF)=\frac{J\alpha_2}{t}\frac{\tau(LD^*)}{\sqrt t}
                -J\tau(MF e_2^*K)+o(1).
\]
By \eqref{lin:skew},
\[
 \frac{\tau(LD^*)}{\sqrt t}
 =\tau(MF K^*K)-t^{-1}\tau\big(M(U_2+F)\big)
 =\tau(MF K^*K)-\sqrt{\lambda_*}\,\tau M+o(1).
\]
Indeed replacing the polars by $C_2,C_3$ leaves only their diagonals
in the last trace. Their sum divided by $t$ tends to $\sqrt{\lambda_*}$
in root mean square. In particular the displayed expression is bounded.

Choose $M=M_\epsilon C_3^{j-1}$ for fixed $j\ge1$. Both traces
containing $K$ vanish by cyclicity, \eqref{lin:smooth} and
Cauchy--Schwarz. For example,
\[
 |\tau(M_\epsilon C_3^{j-1}F K^*K)|
 \le\|KM_\epsilon\|_2\|K\|_2.
\]
The other trace has $\|e_2\|_2$ in place of $\|K\|_2$.
Elsewhere $M_\epsilon$ may be replaced by $I$
at cost $O(\sqrt\epsilon)$. Since $\tau(F^j)\to0$ by triangularity
of $C_3$ and $b_*\sqrt{\lambda_*}=1/\ell_*$, we get
\[
 \lim_{t\to0}\tau(Q^*F^k)=
 \begin{cases}
 -1/\ell_* & k=2,\\
 -h\ell_* & k=0,\\
 0 & k<0\ \text{or}\ k>2.
 \end{cases}
\]
The missing exponent $k=1$ is precisely the moment
that enters~\eqref{lin:target}. The positive exponents $k=j+1$ follow by sending
$\epsilon$
to zero. For negative powers replace $F^*$ by $C_3^*$ and $U_1^*$
by $C_1^*$, leaving upper triangular products. For $k=0$, use
$\bar\xi_1\to\ell_*$ and $\tau V\to0$, since $1/\sqrt\nu\le1$
and $\sigma N\to I$ in normalized squared mean.

For fixed integer $m\ge2$, set $P_m=\sum_{k=0}^m(-F)^k$ and
$T_m=P_m^*P_m/(m+1)$. This Fej\'er kernel is positive semidefinite
and $\tau T_m\to1$. Along any subsequence with $\tau(Q^*F)\to x$,
the bound $\|Q\|_{\rm op}\le1+h$ implies
\[
 -(1+h)\le \lim\tau(Q^*T_m)
   =-h\ell_*-\frac{m}{m+1}x-\frac{m-1}{m+1}\frac1{\ell_*}.
\]
Letting $m$ grow gives $x\le1+h-h\ell_*-1/\ell_*=\zeta_{\rm LF}$.
As $\chi=JA$, \eqref{lin:target} proves \eqref{lin:claim}.

\section{One auxiliary word}\label{sec:word}

Suppose sender 3 could tell sender 2 one extra number after each use
of the channel. The two senders could use it to renew their correlated
states. In fact the channel output and sender 2's old state can convey
this number over a block. The chosen word must leave the prescribed
joint law of the output and the next state nearly unchanged.

In the schemes of Gaarder and Wolf~\cite{GW} and Cover and
Leung~\cite{CL}, each sender uses feedback to decode the other's message.
Bross and Lapidoth~\cite{BL} enlarge the Cover--Leung region
for some discrete channels. Venkataramanan and Pradhan~\cite[condition~(2)]{VP}
regenerate
correlated auxiliary variables across blocks. As in hybrid
coding~\cite{MLK}, we use one codeword for covering and packing.
Here covering must also preserve the output together with \emph{all}
the new states, even though the receiver never needs the word.

\begin{lemma}\label{lem:word}
Suppose $P_i>0$ for all $i$. Let $A=(A_1,A_2,A_3)$ be a centered Gaussian vector
of covariance
$K\succ0$, with three nonempty blocks. Take independent standard
normals $N,Z$ independent of $A$ and put
\[
 U=c_0^\top A_3+\beta N,\quad
 X_i=x_i^\top A_i+\mathbf1_{\{i=3\}}\xi_0 N,\quad
 Y=X_1+X_2+X_3+Z,\quad \nu=\Var Y ,
\]
where $\beta\ne0$ and $\E X_i^2\le P_i$. Suppose $A'$ has the law of
$A$, is independent of $Y$, and its blocks are linear functions of
\[
 (A_1,Y),\qquad(A_2,Y,U),\qquad(A_3,Y,U,N),
\]
respectively. Set $r_i=\Var(U\mid Y,A_i)$ and
$R_*=\Var(U\mid Y,A')$. If
\begin{equation}\label{eq:strict}
 0<r_2<\min\{\beta^2,R_*\},
\end{equation}
then $\CF\ge \tfrac12\log\nu$.
\end{lemma}

Write $D=(A_2,Y)$ and $O=(Y,A')$. Gaussian conditioning turns~\eqref{eq:strict}
into a nonempty
interval of codebook rates. Choose $r$ and $\epsilon>0$ with
\[
 \max\{I(U;A_3), I(U;O)\}+\epsilon < r < I(U;D)-\epsilon .
\]
The first lower bound permits sender 3 to choose the word.
The second allows us to repeat the frame with the prescribed joint law.
The upper bound permits sender 2 to decode. Figure~\ref{fig:frame}
shows what each sender needs at frame end.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,
 box/.style={draw=ink!75,rounded corners=2pt,inner sep=4pt,align=center},
 flow/.style={->,ink,semithick}]
\foreach \y/\i in {2.6/1,1.3/2,0/3}{
 \node[anchor=east] at (-.14,\y) {Sender $\i$};
 \node[box,minimum width=1.2cm] (a\i) at (.65,\y) {$A_\i^n$};}
\node[box] (sel) at (3.47,0)
 {select $U^n$\\ recover $N^n$};
\node[box,fill=ink!4,minimum width=2.1cm,minimum height=3.6cm] (ch)
 at (6.79,1.3) {$n$ uses\\ no feedback\\ used within\\ the frame};
\draw[flow] (a3)--(sel);
\foreach \i in {1,2}
 \draw[flow] (a\i.east)--(ch.west|-a\i)
 node[midway,above] {$X_\i^n=x_\i^\top A_\i^n$};
\draw[flow] (sel.east)--(ch.west|-sel) node[midway,above] {$X_3^n$};
\node[box,minimum width=4.62cm] (u1) at (11.61,2.6)
 {$(A_1^n,Y^n)\to(A_1')^n$};
\node[box,minimum width=4.62cm] (u2) at (11.61,1.3)
 {decode $\widehat U^n$ from $(A_2^n,Y^n)$\\
  $(A_2^n,Y^n,\widehat U^n)\to(A_2')^n$};
\node[box,minimum width=4.62cm] (u3) at (11.61,0)
 {$(A_3^n,Y^n,U^n,N^n)\to(A_3')^n$};
\foreach \k in {1,2,3}
 \draw[flow,pine] (ch.east|-u\k)--(u\k.west) node[midway,above] {$Y^n$};
\draw[flow] (ch.south)--++(0,-.35) node[below] {Receiver observes $Y^n$};
\end{tikzpicture}
\caption{One frame of Lemma~\ref{lem:word}. Sender 3 draws a word
using its state and private randomness. Sender 2 decodes the word
after the frame. Each sender then updates its state by a linear map.
The receiver decodes the three messages over many frames and need
never recover the word.}
\label{fig:frame}
\end{figure}

To apply the lemma, put $r'_i=\Var(U\mid Y,A_i')$ for the renewed blocks,
and let $v_i=\Var(Y\mid A_i)$. When $R_*>0$, the condition $r_2<R_*$
is equivalent to
\begin{equation}\label{eq:price}
 \frac{v_1v_2v_3}{\nu^2}>
 \frac{\beta^2}{r_3}\frac{r'_2}{R_*}\frac{r'_3}{R_*}.
\end{equation}
Indeed, eliminate $N$ through $U$ and let $B_i$ be the derivative
of the $i$th update with respect to $A_i$ at fixed $Y,U$.
The map $(A,N,Z)\mapsto(A',U,Y)$ has absolute Jacobian
$|\beta\prod_i\det B_i|$. Comparing covariance determinants gives
$R_*=\beta^2\prod_i(\det B_i)^2/\nu$. Conditioning on $Y$ for
sender 1 and on $(Y,U)$ for the others gives
\[
 (\det B_1)^2=\nu/v_1,\qquad
 (\det B_i)^2=\nu r'_i/(v_i r_i),\qquad i=2,3 .
\]
The factors $\det\Cov(A_i)$ cancel because the update preserves the
state law. Substitution gives~\eqref{eq:price}.

\begin{proof}[Proof of Lemma~\ref{lem:word}]
A frame consists of $n$ channel uses in parallel, followed by the
state updates. We first construct a frame that nearly reproduces
$P_O^{\otimes n}$ from $P_A^{\otimes n}$. This is possible even though
the selected word is discrete for a fixed codebook. Independence of
$A'$ and $Y$ will then let us repeat the frame.

\smallskip\noindent\textit{Selection and decoding in one frame.}
Draw a codebook $\mathcal C$ of $m=\lceil e^{nr}\rceil$ independent
words $u_j$ with law $P_U^{\otimes n}$. Given $A_3^n$, sender 3 uses
a private uniform seed to choose $j$ with probability $L_j/\sum_k L_k$,
where
\[
 L_j=\prod_{s=1}^n
 \frac{f_{U\mid A_3}(u_{js}\mid A_{3s})}{f_U(u_{js})}.
\]
This is the likelihood encoder~\cite{SCP}. Sender 3 solves for $N^n$
using $U^n=u_j$. At frame end sender 2 looks for a unique index whose
word has information density with $D^n$ exceeding $n(r+\epsilon)$,
using a fixed index on failure. For now leave all inputs unclipped.

For a fixed book let $P_{\mathcal C}$ be the resulting law of
$(A^n,Z^n,j)$ starting from $n$ independent copies of $(A,Z)$.
Compare it with $Q_{\mathcal C}$, which assigns index $j$ the measure
$(L_j/m)\,dP_A^{\otimes n}\,dP_Z^{\otimes n}$. Each $L_j$ integrates
to one. Under $Q_{\mathcal C}$ the index is uniform and, given $j$,
$(A^n,N^n,Z^n)$ has its reference law conditional on $U^n=u_j$.
Averaging over books recovers the reference product law. Given $j$,
the unused words remain independent of this experiment.

\smallskip\noindent\textit{The error of one frame.}
Use total variation distance $d_{\rm TV}$, half the $L^1$ distance.
For $B=A_3,D,O$ put $g_B=f_{U,B}/(f_U f_B)$ and denote its product
over $n$ positions by $g_{B,n}$. Thus the decoding test uses
$\log g_{D,n}$. For $B=A_3,O$ put
\[
 T_B=\frac12\int\left|m^{-1}\sum_j g_{B,n}(u_j,b)-1\right|
                 dP_B^{\otimes n}(b).
\]
Then $T_{A_3}=d_{\rm TV}(P_{\mathcal C},Q_{\mathcal C})$ because
the conditional index laws agree given the states and noise.
Also $T_O$ is the distance from $P_O^{\otimes n}$ of the
$Q_{\mathcal C}$ output and updated states using the true word.

For $a_n=\exp(n(I(U;B)+\epsilon))$ we use the following
soft-covering estimate (cf.~\cite{Cuff}).
\[
 2\E_{\mathcal C} T_B
 \le \sqrt{a_n/m}+2P_{U,B}^{\otimes n}\{g_{B,n}>a_n\}.
\]
Indeed, at fixed $b$ the summands have mean one. Truncation to
$g_{B,n}\le a_n$ bounds their second moments by $a_n$. Apply
Cauchy--Schwarz to the centered truncated average and integrate
the discarded term and its mean. Both terms decay exponentially
by the choice of $r$ and the finite moment generating function of
the Gaussian log density ratio near zero.

In the unclipped experiment let $E_n$ be the event that the decoder
errs, some input exceeds $\log n$ in magnitude, or
$n^{-1}\sum_{s=1}^n X_{is}^2>P_i+n^{-1/4}$ for some $i$.
In the averaged $Q_{\mathcal C}$
experiment the true word misses the threshold with exponentially
small probability. Each unused word passes with probability at most
$e^{-n(r+\epsilon)}$ since the density ratio has mean one.
Gaussian and chi-square tails for the other two events give, for some $a>0$,
\[
 \E_{\mathcal C}Q_{\mathcal C}(E_n)
 \le C\big(e^{-an}+n e^{-a(\log n)^2}+e^{-a\sqrt n}\big).
\]
Decreasing $a$ once if necessary, for each sufficiently large $n$
we can fix a book with
$T_{A_3}+T_O+Q_{\mathcal C}(E_n)\le\delta_n=e^{-a(\log n)^2}$.

In data frames clip each transmitted symbol at $\log n$ in magnitude.
Keep the internal formulas and use the actual feedback.
Off $E_n$ the clipped procedure and the unclipped update with the
true word agree on the same states, noise and index. Thus starting
from $P_A^{\otimes n}$ the actual output and renewed states are within
$\delta_n$ of $P_O^{\otimes n}$ in total variation by the triangle inequality.
Also $P_{\mathcal C}(E_n)\le\delta_n$.

\smallskip\noindent\textit{Preparation and $F$ data frames.}
For one frame position give the senders independent centered Gaussian
vectors of joint covariance $\tau^2 I$. Choose $\tau$ large and a matrix $G$
with $G^\top G=K^{-1}-\tau^{-2}I\succ0$. For each row the senders
transmit their respective contributions to its inner product with
the joint vector. Replacing a row by $k$ copies divided by $\sqrt{k}$
preserves the Gram matrix and meets each expected power for large $k$.
There is no clipping in preparation. Each sender subtracts its
posterior mean using the common outputs. The Gaussian error has
covariance $(\tau^{-2}I+G^\top G)^{-1}=K$ and is independent of
these outputs. With $c$ rows after splitting for one position, $n$
independent preparations take $cn$ uses. The number $c$ is independent
of $n$ and $F$.

After frame $j$ compare the joint law of all outputs so far and the
current states with
\[
 P_{\rm prep}\otimes P_Y^{\otimes jn}\otimes P_A^{\otimes n},
\]
where $P_{\rm prep}$ is the law of the preparation outputs $\mathsf Y_{\rm prep}$.
The distance $d_j$ starts at $d_0=0$. Each frame uses only the current states,
a fresh private seed and fresh noise. Applying this transition to
both laws contracts total variation. Starting from the reference
law adds at most $\delta_n$ by the one-frame estimate. Hence
$d_j\le d_{j-1}+\delta_n\le j\delta_n$.
The probability of $E_n$ in frame $j$ is likewise at most
$d_{j-1}+\delta_n$. Since clipping bounds the power by $\log^2 n$,
each sender's expected power over all $b_n=(c+F)n$ uses is at most
\[
 P_i+\rho_n,\qquad \rho_n=n^{-1/4}+F\delta_n\log^2 n .
\]

\smallskip\noindent\textit{Output entropy.}
Write $\mathsf Y$ for all $b_n$ outputs and $\mathsf Y^\circ$ for
their reference counterpart. Let $\mathsf T_i$ collect sender $i$'s
initial Gaussian vectors and any private seeds. Given these records
and past outputs, the current inputs are determined even after a
decoding error. Thus
\[
 h(\mathsf Y\mid\mathsf T_1,\mathsf T_2,\mathsf T_3)=b_n h(Z),
 \qquad h(\mathsf Y^\circ)\ge cn h(Z)+Fn h(Y).
\]
For fixed $F$ both output laws have second moments $O(b_n)$ and
densities bounded by $(2\pi)^{-b_n/2}$ by the unit-noise conditional
densities and $\nu\ge1$. Their distance is $p\le F\delta_n$.
Remove the common mass and normalize each remainder of mass $p>0$.
Its entropy lies between $\frac{b_n}2\log(2\pi)+\log p$ and
$\frac{b_n}2\log(C/p)$ by the density bound and Gaussian maximal
entropy. The binary mixing entropy is at most $\log 2$, so
\[
 |h(\mathsf Y)-h(\mathsf Y^\circ)|
 \le \log 2+C b_n p\log(e/p)=o(n).
\]
At $p=0$ the difference vanishes. Discarding the final states therefore gives
$I(\mathsf T_1,\mathsf T_2,\mathsf T_3;\mathsf Y)
\ge nF\,\tfrac12\log\nu-o(n)$.

\smallskip\noindent\textit{Outer coding and power.}
Reset after $b_n$ uses. This gives a memoryless MAC with independent
inputs $\mathsf T_i$. We spell out the random coding argument~\cite{EGK}
because each sender's energy can depend on all three inputs.
For $i=1,2,3$ let $J_i=I(\mathsf T_i;\mathsf Y\mid\mathsf T_{<i})$.
Independence gives
\[
 J_i\ge I(\mathsf T_i;\mathsf Y)\ge I(\mathsf T_i;\mathsf Y_{\rm prep})>0 .
\]
Indeed $G$ has full column rank, so for each sender some preparation
output has nonzero covariance with a coordinate of its record.
For every nonempty $S\subseteq\{1,2,3\}$ define
\[
 \imath_S=\log\frac{f_{\mathsf Y\mid\mathsf T_1,\mathsf T_2,\mathsf T_3}}
                       {f_{\mathsf Y\mid\mathsf T_{S^c}}},\qquad
 I_S=\E\imath_S\ge\sum_{i\in S}J_i .
\]
The inequality follows by giving the complementary inputs first in
the chain rule, since conditioning on further independent inputs
can only increase each increment.

Fix $0<2\eta<\min_i J_i$. For sender $i$ draw
$\lfloor e^{L(J_i-2\eta)}\rfloor$ independent words of $L$ independent
records. Decode the unique tuple whose average information density
exceeds $I_S-\eta$ for every $S$. The ensemble mean error is at most
\[
 \sum_{S\ne\varnothing}
 \Pr\left\{L^{-1}\sum_{\ell=1}^L\imath_{S,\ell}\le I_S-\eta\right\}
 +7e^{-L\eta}=o(1).
\]
For a tuple wrong precisely on $S$, the wrong records are independent
of the output and the correct records. Thus the likelihood ratio for
that test has mean one. The union bound gives the exponential term.
The true tuple obeys the law of large numbers since
$I_S\le\sum_i J_i<\infty$ and $\Pr\{\imath_S<-t\}\le e^{-t}$ for $t>0$.

At each outer position average the power over all message tuples
and channel noises. These averages are independent across positions
in the ensemble, with second moments bounded uniformly in $L$ by
Jensen's inequality, Gaussian preparation and clipping. Chebyshev's
inequality bounds the probability that any sender's overall power
exceeds $P_i+\rho_n+\eta$ by $C_{n,F}/(L\eta^2)$. Markov's inequality
for the error now gives deterministic books meeting all three bounds
with vanishing error. The messages specify the records, including
the seeds. Append $\lceil Lb_n(\rho_n+\eta)/\min_i P_i\rceil$
silent uses to meet the exact powers. Letting $L\to\infty$ and
then $\eta\downarrow0$ gives
\[
 \CF\ge \frac{\sum_i J_i}{b_n(1+\rho_n/\min_i P_i)} .
\]
By the chain rule and the entropy estimate,
$\sum_i J_i\ge nF\,\tfrac12\log\nu-o(n)$. Let $n\to\infty$ with
$F$ fixed, then $F\to\infty$.
The factor $F/(F+c)$ tends to one, proving the lemma.
\end{proof}

\section{A state update with two extra coordinates}\label{sec:lift}

The two strong senders must agree rather closely on the signal they
send, yet retain enough of their difference to carry private information.
The difficulty comes at the end of a frame. Each strong sender has four
old coordinates and gains one more from the auxiliary word. Which
direction should it discard? The word must remain uncertain even to
someone given \emph{both} new states and the weak sender's state.
We shall pass the fresh coordinate through two positions before dropping
it. Small rotations and tilts of the retained variables will control how much
of the discarded direction can be recovered.

Write $z=\sqrt t$, $\ell=\ell_*$, $u=u_*$, and assume $W>12$, so $a=\sqrt
W=u/(2\ell^3)$.
We work first in units in which
\[
 1/f+1/g=\ell,\qquad J=f+g,\qquad
 \omega=(g-f)/J,\qquad A=\omega/(2J).
\]
Indeed, replacing $(f,g,P)$ by $(hf,hg,P/h^2)$ with
$h=(1/f+1/g)/\ell$ preserves the powers, $J\sqrt P$ and $t^2/J$,
hence also $H$. The new $t=P^{-1/4}$ is $\sqrt h$ times the old
one, so that the normalized $A t^3$ is precisely the original $A t^3$.

\subsection{The limiting equations}

Regard centered jointly Gaussian variables as vectors with inner product
$\langle X,Y\rangle=\E XY$. For a column $X$, write
$\operatorname{Gr}(X)=\E XX^\top$. We use three groups of coordinates,
\[
 \underbrace{\mathbf W=(T,H_0)^\top}_{\text{weak sender}},\qquad
 \underbrace{V,Q,L_1,L_2}_{\text{common parts}},\qquad
 \underbrace{B,D,\Gamma_1,\Gamma_2}_{\text{scaled differences}}.
\]
Here and below $L$ and $\Gamma$ are the two-component columns.
Only the weak sender observes its group directly. The other two groups
describe sums and differences of local observations to be specified
below. In particular, a common part need not be known to either sender.

The first two groups each have identity Gram matrix, and the last two
are orthogonal to one another. At the limit $L\perp\mathbf W$.
We also call the scaled differences
angular coordinates, since $B$ describes the small angle between the
transmitted directions.
Take $\Var B=1$ and put
\[
 C=\Cov((V,Q)^\top,\mathbf W)=
 \begin{pmatrix}u&0\\q&v\end{pmatrix},\qquad
 m=\Cov(B,\mathbf W)=(w,h_B),\quad n=(q,v).
\]
The remaining covariances involving the differences are free, subject
to positive definiteness of the whole Gram matrix. Set
\[
 d=\langle D,B\rangle,\quad e=\Cov(\Gamma,B)=(e_1,e_2)^\top,\quad
 D_c=D-dB,\qquad \Gamma_c=\Gamma-eB .
\]
Let $Z_{\rm ph}$ and $N$ be independent standard normals independent of the
ten coordinates. They represent the channel noise and the fresh private
random variable at sender 3. Define
\[
 G=\ell\{a(T-uV-wB-qQ)+Z_{\rm ph}\},\qquad
 \Pi=G-\rho\Gamma_{2c}.
\]
Write $\operatorname{Rot}(\theta)=\exp(\theta J_2)$, where
$J_2=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
and let $\mathcal R=\operatorname{Rot}(\theta)$,
$O=\operatorname{Rot}(\phi)$. The update to be realized in the limit is
\begin{equation}\label{lift:mark}
\begin{gathered}
\begin{aligned}
 \mathbf W'&=O\binom{(T-uV)/\ell}{H_0},&
 (V',Q')^\top&=\mathcal R\binom{B}{Q},\\
 L'&=\binom{N}{L_1},&
 \Gamma'&=\binom{\Pi}{\Gamma_{1c}},
\end{aligned}\\
 \binom{B'}{D'}=\mathcal R
 \binom{sG+m_1\Gamma_{1c}+m_2\Gamma_{2c}}
 {D_c+pG+y_1\Gamma_{1c}+y_2\Gamma_{2c}} .
\end{gathered}
\end{equation}
The final row of \eqref{lift:mark} uses real coefficients, as does $\Pi$.
The first shift sends $(L_1,L_2)$ to $(N,L_1)$. Its counterpart on
the differences sends $(\Gamma_1,\Gamma_2)$ to $(\Pi,\Gamma_{1c})$.

We require equality of the old and new Gram matrices. Only 22 scalar
equations remain after the identities in \eqref{lift:mark}. Four match
$C$, eight match the covariances of $(B,D,\Gamma_1,\Gamma_2)$ with
$\mathbf W$, and ten match the Gram matrix of the differences. Indeed
$G,D_c,\Gamma_c$ are orthogonal to $B,Q$, and $N,L_1$ are
orthogonal to all the other renewed coordinates. Call a solution
\emph{regular} if the full old Gram matrix is positive definite and
these equations have differential of rank 22 in the free moments,
angles and coefficients, at fixed $\ell$. A nonsingular enlarged system
with additional smooth constraints suffices, since its first 22 rows
are then independent.

At any such solution,
\begin{equation}\label{lift:det}
 |s\rho+m_2|=1.
\end{equation}
To see this, project off the unit coordinate $V$ by
replacing $T$ with $T-uV$, then drop $V$ and divide this residual by
$\ell$. This multiplies the Gram determinant by $\ell^{-2}$.
Adjoining $G$ restores the factor $\ell^2$ through $Z_{\rm ph}$.
Replacing $L_2$ by $N$, subtracting multiples of $B$, and applying the
rotations preserve the determinant. The remaining map from
$(G,D_c,\Gamma_{1c},\Gamma_{2c})$ to the four differences, before
rotation, has matrix
\[
 \begin{pmatrix}
 s&0&m_1&m_2\\ p&1&y_1&y_2\\ 1&0&0&-\rho\\ 0&0&1&0
 \end{pmatrix}.
\]
Its determinant is $s\rho+m_2$. In particular $\Gamma_{2c}$ lies in
the span of the four new differences.

Define
\[
 F=\diag(1/\ell,1)O^\top,\quad
 K=\binom{m}{n} F,\quad M_0=I-C^\top C .
\]
Thus $K$ gives the covariances of $(B,Q)$ with $\mathbf W'$.
Each shift through one of the two extra coordinates propagates
covariance with the weak state by a factor $F$. Thus terms that
pass through two, one or zero shifts have factors $F^2,F,I$.
In the projection cost below, the row multiplying $-\gamma$ in $P_0$ is
\begin{equation}\label{lift:cancel}
 \mathcal Q=(1+s,p)KF^2+(m_1,y_1)KF
             +(m_2+(1+s)\rho,y_2+p\rho)K .
\end{equation}
For $\gamma,\xi>0$ write $K_1$ for the first row of $K$ and put
\begin{equation}\label{lift:price}
\begin{aligned}
 P_0&=\left(\frac{\Cov(\Pi,\mathbf W')}{2\gamma}-\xi K_1\right)F^2
                   -\gamma\mathcal Q,\\
 \Phi&=\xi^2+2P_0M_0^{-1}P_0^\top+
             \frac{\Var\Gamma_2+e_1^2}{2\gamma^2}.
\end{aligned}
\end{equation}
The three terms come from the power spent on $N$, the projection on
the weak state, and the two different local views of the shift.

\begin{proposition}\label{lift:prop}
At a regular solution of \eqref{lift:mark}, take $\gamma,\xi>0$
and define $\Phi$ by~\eqref{lift:price}. If
$\Phi<2\ell\omega(aw-\chi)$ for some real $\chi$, then in the
normalized units
\[
 \liminf_{P\to\infty}\frac{\CF-H}{t^3}\ \ge\ \frac{\omega}{2J}\chi .
\]
When $\mathcal Q=0$, varying $\gamma,\xi$ and taking the supremum
over $\chi<aw$ gives the lower bound $\omega aw/(2J)$.
\end{proposition}

For the last assertion, take $\xi=1/\gamma$ and let $\gamma$ grow.
Equation \eqref{lift:price} gives $\Phi=O(\gamma^{-2})$. We prove the
first assertion at each fixed choice of $\xi,\gamma,\chi$, so this
argument takes the limit in power first.

\subsection{The local observations}

We prove Proposition~\ref{lift:prop} by constructing the stationary
update in Lemma~\ref{lem:word}. Fix 22 free parameters giving a
nonsingular minor at the regular solution. We will vary them with $z$,
keeping all identities for the old Gram matrix except one. Allow
$\Cov(L,\mathbf W)=z\mathcal B$ for a free two-by-two matrix
$\mathcal B$. Set
\[
 \eta=g\xi,\quad \kappa=\gamma+\ell\eta,\quad
 \Lambda=-\xi^2-\ell\omega\chi,\quad \delta=\sqrt{1+\Lambda t},
 \qquad (b_2,b_3)=\frac{\delta}{J}(g,f).
\]
Set $\tau_2=1$, $\tau_3=-1$ and write $c_i=\cos(b_it)$,
$s_i=\sin(b_it)$. The actual state of sender 1 is $\mathbf W$.
Sender $i=2,3$ holds two pairs $(\mathsf P_i,\mathcal L_i)$, where
\[
 \mathsf P_i=\binom{S_i}{Q_i}=\binom{c_iV+\tau_i s_i B}{Q+\tau_i tD/2},
 \qquad \mathcal L_i=L+\frac{\tau_i z}{2\gamma}\Gamma .
\]
For $z>0$ small this change of coordinates is invertible. The determinant
in the $(V,B)$ pair is $-\sin(\delta t)$. Use the inputs and auxiliary
word
\begin{equation}\label{lift:local}
\begin{aligned}
 X_1&=aT,\qquad X_2=ft^{-2}S_2,\qquad
 X_3=\sqrt{g^2t^{-4}-\eta^2/t}\,S_3-\eta N/z,\\
 U&=-S_3/(tb_3)+z\kappa N+z\gamma\rho\,\mathcal L_{3,2}.
\end{aligned}
\end{equation}
All three powers are exact. The interpretation of $B$ in Section~\ref{sec:cuts} is
now visible. Indeed, at fixed design the Gaussian inputs in \eqref{lift:local}
satisfy
\[
 \frac{X_2}{f\sqrt P}-\frac{X_3}{g\sqrt P}
    =tB+O(t^{3/2})
\]
in $L^2$, since $b_2+b_3=1+O(t)$.  Thus $B$ is the
limiting unit difference of the strong inputs.
 Sender 3 forms $U$ privately. Sender 2
will decode it after receiving the feedback. Write
\[
 Y_0=t^2Y/J,\quad C_U=U+Y_0/(tb_3),\quad
 B_i^0=C_U-z\gamma\rho\,\mathcal L_{i,2}.
\]
In particular $B_2^0-B_3^0=-t\rho\Gamma_2$. The last term of
$U$ lets us introduce this difference through purely local subtractions.

For a list $E$, let $X_{\perp E}$ denote the residual of $X$ after
orthogonal projection off the span of $E$. Put
$\mathcal W_E(X)=\operatorname{Gr}(X_{\perp E})^{-1/2}X_{\perp E}$,
using the positive symmetric square root. For a scalar write $[X]_E$.
Use $\mathbf W'=O\mathcal W_{Y_0}(\mathbf W)$ and set
\[
 \mathcal D_i=(Y_0,B_i^0,Q_i,\mathcal L_i),\qquad
 N_3=[N]_{\mathcal D_3},\qquad
 N_2=\left[\frac{B_2^0-(S_2-Y_0)/(tb_2)}{z\gamma}\right]_{\mathcal D_2}.
\]
Both senders now have a direction close to $N$. Put
$I_i=(N_i,\mathcal L_{i,1})^\top$, $E_i^0=-\mathcal L_{i,2}$.
Sender $i$ retains a perturbation of $I_i$ and discards the residual
of $E_i^0$ after projection on the output and the four retained
coordinates.

Write $\mathbf e_j$ for the standard basis vectors in the plane. Set
\[
 \mathbf r=\binom{s}{p},\quad M_y=\begin{pmatrix}m_1&m_2\\y_1&y_2\end{pmatrix},
 \quad H_N=\gamma\mathbf r,\quad
 H_L=\gamma\big[M_y+(\mathbf e_1+\mathbf r)\rho\mathbf e_2^\top\big].
\]
Let $H_{L,j}$ denote column $j$. Besides the 22 parameters and
$\mathcal B$, use two angles $\psi,\psi_L$, a two-by-two matrix $g_L$
and two columns $g_E,g_\Gamma$ in the plane. Update the first pair by
\begin{equation}\label{lift:pairs}
\begin{aligned}
 F_i^0&=\binom{B_i^0}{Q_i}+z(H_L\mathcal L_i+H_N N_i)
                   +\tfrac12\tau_i z^3(g_L I_i+g_E E_i^0),\\
 \mathsf P_i'&=\operatorname{Gr}(\mathsf P_i)^{1/2}\mathcal R
  \operatorname{Rot}(\tau_i t\psi/2)\,\mathcal W_{Y_0}(F_i^0).
\end{aligned}
\end{equation}
To preserve the local Gram matrix, put
$D_i=\Cov(\mathcal L_i,\mathsf P_i)\operatorname{Gr}(\mathsf P_i)^{-1}$,
$\Sigma_i=\operatorname{Gr}(\mathcal L_i-D_i\mathsf P_i)$ and take
\begin{equation}\label{lift:last}
\begin{aligned}
 \mathcal L_i'&=D_i\mathsf P_i'+\Sigma_i^{1/2}
 \operatorname{Rot}(\tau_i t\psi_L/2)\,
 \mathcal W_{Y_0,\mathsf P_i'}(I_i+\tfrac12\tau_i t g_\Gamma E_i^0),\\
 E_i&=[E_i^0]_{Y_0,\mathsf P_i',\mathcal L_i'} .
\end{aligned}
\end{equation}
The four renewed coordinates are orthogonal to $Y$, as is $\mathbf W'$.
All coefficients depend only on the design. The variables on the right
are available locally under Lemma~\ref{lem:word}.

\subsection{Recovering the limiting equations}

To check stationarity we undo the change of coordinates on the updated states.
In particular,
\[
 V'=\frac{s_3 S_2'+s_2 S_3'}{\sin(\delta t)},\qquad
 B'=\frac{c_3 S_2'-c_2 S_3'}{\sin(\delta t)},\qquad
 D'=\frac{Q_2'-Q_3'}t,\qquad
 \Gamma'=\frac{\gamma}{z}(\mathcal L_2'-\mathcal L_3').
\]
The common $Q',L'$ are the respective averages. To pass to $z=0$ we
realize the old variables in a fixed Euclidean space by Cholesky
factorization. All expansions below hold for nearby parameters
\emph{before} imposing stationarity. This matters because the divisions
by $t$ and $z$ must be removable on a neighborhood.

We use the following elementary observation about analytic division.
For a list $E$ of full rank the projection formula is
\[
 X_{\perp E}=X-\Cov(X,E)\operatorname{Gr}(E)^{-1}E .
\]
It is real analytic, as is $\mathcal W_E(X)$ when the residual Gram
matrix is positive definite. Indeed the derivative of squaring at a
positive definite root $S$ is $H\mapsto SH+HS$, an invertible map on
symmetric matrices. If two arguments of an analytic map differ by
$z^k$ times an analytic function, so do their images, by Taylor
expansion about the second argument. This applies also to the
conditioning list as part of the argument. All these statements
hold jointly in $z$ and the free parameters.

\smallskip\noindent\emph{Cancellation in the two local estimates.}
Put
\[
 g_z=\sqrt{g^2-\eta^2t^3},\quad
 A_z=aT+Z_{\rm ph}-\frac{\eta^2tS_3}{g_z+g},\quad
 H_z=\frac{S_2-S_3}{\delta t},\quad B^\sharp=\frac{S_2-Y_0}{tb_2}.
\]
Since $s_2+s_3=\delta t+O(t^3)$ and $c_2-c_3=O(t^2)$,
$H_z$ is analytic with value $B$ at zero. The exact identity
$JY_0=fS_2+gS_3+t^2 A_z-\eta z^3 N$ gives
\begin{align*}
 B_3^0&=H_z+\frac{t A_z}{f\delta}
                      +z\left(\kappa-\frac{\eta}{f\delta}\right)N,\\
 B^\sharp&=H_z-\frac{t A_z}{g\delta}+\frac{z\eta}{g\delta}N,\\
 \frac{B_2^0-B^\sharp}{z\gamma}
 &=\frac{\kappa-\eta\ell/\delta}{\gamma}N+
 \frac z\gamma\left(\frac{\ell A_z}{\delta}-\rho\Gamma_2\right).
\end{align*}
At zero the list $\mathcal D_i$ becomes $(V,B,Q,L)$ with identity
Gram matrix. In the last line the coefficient of $N$ is $1+O(t)$.
Projecting the order-$z$ correction off the limiting list leaves
$z\Pi/\gamma$. Only $B_i^0$ in the conditioning list has an order-$z$
component along $N$, with coefficient $\alpha=\gamma+\xi$. Hence
\begin{equation}\label{lift:N}
 N_3=N-z\alpha B+O(t),\qquad N_2-N_3=z\Pi/\gamma+O(t).
\end{equation}
Conditioning instead on $Y_0,(S_2-Y_0)/(tb_2),Q_2,\mathcal L_2$ gives
$r_2=t\gamma^2+o(t)$, since the limiting conditioning list is still
independent of $N$. Thus $r_2<t\kappa^2=\Var(U\mid\mathsf P_3,\mathcal L_3)$.

\smallskip\noindent\emph{Division in the state coordinates.}
At zero the weak residual Gram matrix is $\diag(\ell^2,1)$.
The first pair, the last pair and the discarded scalar each have
identity residual Gram matrix at their normalization step, since
$V,(B,Q),(N,L_1),-L_2$ are mutually orthogonal unit coordinates.
Thus every local update is analytic. By~\eqref{lift:N}, both
$F_i^0$ have the same value and first derivative at zero. The
rotation arguments in~\eqref{lift:pairs} differ by $O(t)$ and the
old pair Gram roots are $I+O(t^2)$. The observation on analytic
division now gives $\mathsf P_2'-\mathsf P_3'=O(z^2)$ throughout the
parameter neighborhood. In particular, all first-pair quotients
extend analytically, since $\sin(\delta t)/z^2\to1$ and
$c_2-c_3=O(t^2)$. Similarly $\mathcal L_i'$ have the common limit
$(N,L_1)^\top$, so their difference is divisible by $z$.

Put $Z_b=(B,Q)^\top$. From \eqref{lift:pairs} and \eqref{lift:N},
\[
 \frac{F_2^0-F_3^0}{t}\ \longrightarrow\
 X=\binom{0}{D}+(M_y+\mathbf r\rho\mathbf e_2^\top)\Gamma+\mathbf r\Pi .
\]
This vector is orthogonal to $V$, so projecting off $Y_0$ does not
change the limit. For $M=\Cov(X,Z_b)$ the subsequent whitening
subtracts $(M+M^\top)Z_b/2$, by differentiating the inverse square
root at the identity. The old pair Gram roots are $I+O(t^2)$.
The second column of $M$ vanishes and $M_{21}=d+p\rho e_2+y_1e_1+y_2e_2$.
Thus $(V',Q')^\top$ tends to $\mathcal R Z_b$ and $(B',D')^\top$ to
\[
 \mathcal R(X-MZ_b)+(\psi-M_{21}/2)J_2\mathcal R Z_b .
\]
The first term is exactly the last row of \eqref{lift:mark}.
Imposing $\langle V',D'\rangle=0$ fixes $\psi=M_{21}/2$ at zero.

For the other pair, $D_i=O(z^3)$ and $\Sigma_i=I+O(t)$. We get
\begin{equation}\label{lift:normal}
\begin{aligned}
 \mathcal L_{i,1}'&=N+z\left[
 \frac{(1+\tau_i)\Pi}{2\gamma}-(\alpha\mathbf e_1+H_N)^\top Z_b
 \right]+O(t),\\
 \mathcal L_{i,2}'&=L_1+z\left[-H_{L,1}^\top Z_b+
                    \frac{\tau_i\Gamma_{1c}}{2\gamma}\right]+O(t),\\
 E_i&=-L_2+z\left[H_{L,2}^\top Z_b-
                    \frac{\tau_i\Gamma_{2c}}{2\gamma}\right]+O(t).
\end{aligned}
\end{equation}
Indeed $N_i,\mathcal L_{i,1},-\mathcal L_{i,2}$ have Gram matrix
$I+O(t)$ before projection. The tilts in $F_i^0$ contribute
$zH_N,zH_{L,1},-zH_{L,2}$ to the respective projection coefficients
on the first pair. Projecting each signed difference also removes its
$B$ component. These projections change the Gram matrix only by $O(t)$,
so the last normalizations preserve the displayed first-order terms.

Thus~\eqref{lift:normal} recovers both shifts in~\eqref{lift:mark}.

\subsection{Exact stationarity}

The Gram matrix of ten coordinates has 55 independent entries.
The three local updates preserve $3+10+10=23$ entries, leaving 32.
We will match them by $22+1+4+4+1$ scalar equations. Four more
equations control how much of the discarded direction can be
predicted from the new state. Write
\[
 \mathcal C'=(V',Q',L_1',L_2',T',H_0')^\top,\qquad
 \mathcal A'=(B',D',\Gamma'_1,\Gamma'_2)^\top,\qquad
 \bar E=(E_2+E_3)/2 .
\]
Impose the 22 moment equations of \eqref{lift:mark} on the actual
renewed coordinates and require $\langle V',D'\rangle=0$. The
remaining 13 equations are
\begin{equation}\label{lift:system}
\begin{aligned}
 z^{-1}\Cov(L',\mathbf W')&=\mathcal B,&
 z^{-1}\Cov(L',(B',D')^\top)&=0,\\
 z^{-1}\langle L_1',\Gamma_2'\rangle&=0,&
 z^{-1}\Cov(\bar E_{\perp\mathcal C'},\mathcal A')&=0 .
\end{aligned}
\end{equation}
Every divided numerator vanishes at zero for all nearby choices of
the parameters. Indeed $I_*=(N,L_1)^\top$ and $E_*=-L_2$ are then
orthogonal to one another, to the weak state and to all the differences,
even before fixing $\psi$. The Gram matrix of $\mathcal C'$ is
nonsingular there. Thus \eqref{lift:system} also extends analytically.

\smallskip\noindent\emph{Solving at zero.} First eliminate $\psi$. The next 22
equations are regular
by hypothesis. Write $\mathcal B_j$ for row $j$ of $\mathcal B$.
By \eqref{lift:normal} and $\Cov(L,\mathbf W')=z\mathcal B F+O(z^3)$,
the drift equations at zero determine these two rows successively,
\[
 \mathcal B_1=\frac{\Cov(\Pi,\mathbf W')}{2\gamma}
                     -(\alpha\mathbf e_1+H_N)^\top K,\qquad
 \mathcal B_2=\mathcal B_1 F-H_{L,1}^\top K .
\]
In particular $\mathcal B_2 F-H_{L,2}^\top K=P_0$, giving precisely
the powers $F^2,F,I$ in \eqref{lift:cancel}.

For the remaining nine equations the dependence at zero on
$g_L,\psi_L,g_E,g_\Gamma$ is affine. To see the full derivative, the
changes induced by these parameters in the extracted differences are
\begin{align*}
 \Delta(B',D')^\top
   &=z\mathcal R(\Delta g_L I_*+\Delta g_E E_*)+O(t),\\
 \Delta\Gamma'
   &=z\gamma\big(\Delta\psi_L J_2 I_*+\Delta g_\Gamma E_*\big)+O(t).
\end{align*}
In the first line the opposite tilts in \eqref{lift:pairs} have
difference of order $z^3$, divided by $t$. Their leading directions
are orthogonal to $V,B,Q$, so projection and whitening add no term at
this order. The effect on \eqref{lift:last} before extraction is only
$O(z^3)$. In the second line the relative rotation and tilt have size
$t$, multiplied by $\gamma/z$. The tilt is along $E_*$, orthogonal
also to $I_*$. None of these variations changes $\bar E$ or
$\mathcal C'$ through order $z$.

It follows that the two-by-two zero block in \eqref{lift:system}
has derivative $\Delta g_L^\top\mathcal R^\top$, the scalar equation
has derivative $-\gamma\Delta\psi_L$, and the last four equations have
column derivative $(\mathcal R\Delta g_E,\gamma\Delta g_\Gamma)$,
stacking the two blocks. Projection off $\mathcal C'$ leaves this last
derivative unchanged since $E_*\perp\mathcal C'$ at zero. Thus the nine
adjustments solve the remaining
equations uniquely at zero.

\smallskip\noindent\emph{The Jacobian.}
Use the phase coordinate $\widehat\psi=\psi-M_{21}/2$. At $z=0$,
$\langle V',D'\rangle=-\widehat\psi$, independently of the other
variables. After setting $\widehat\psi=0$ the next 22 equations
are precisely the regular system, with chosen minor $J_{22}$.
List the two drift rows as columns and take the residuals in
\eqref{lift:system} as left side minus right side. In the order
$\widehat\psi$, the 22 regular parameters, $\mathcal B$, $g_L$,
$\psi_L$, $g_E$, $g_\Gamma$, the Jacobian is block lower triangular.
Its diagonal blocks are
\[
 -1,\quad J_{22},\quad
 \begin{pmatrix}-I&0\\ F^\top&-I\end{pmatrix},\quad
 (X\mapsto X^\top\mathcal R^\top),\quad
 -\gamma,\quad\mathcal R,\quad\gamma I_2 .
\]
The absolute determinant is $\gamma^3|\det J_{22}|>0$. The implicit
function theorem gives a solution for every sufficiently small $z>0$.

\smallskip\noindent\emph{Recovery of all mixed moments.}
From the local variances
of $S_i'$ and $\Var B'=1$,
\[
 c_i(\Var V'-1)+2\tau_i s_i\langle V',B'\rangle=0 .
\]
The absolute determinant is $2\sin(\delta t)>0$. The two $Q_i'$
variances and the prescribed $\Var D'$ similarly give $\Var Q'=1$
and $Q'\perp D'$. In $\langle S_i',Q_i'\rangle$ the $B',D'$ term
equals its old value, and $V'\perp D'$. This leaves the invertible
system with rows $(c_i,\tau_i s_i)$ for the two inner products of
$V',B'$ against $Q'$, so both vanish.

Adding and subtracting the local Gram matrices of $\mathcal L_i'$
now yields $\operatorname{Gr}(L')=I$ and a skew-symmetric cross matrix
between $L'$ and $\Gamma'$. Its one specified off-diagonal entry is
zero. For the remaining local products put $h=z/(2\gamma)$ and $k=t/2$.
In the products of $\mathcal L_i'$ with $S_i'$ and $Q_i'$, subtract
the already fixed terms $hs_i\Cov(\Gamma,B)$ and $hk\Cov(\Gamma,D)$,
respectively. Since $L'\perp B',D'$, dividing the first identity by
$c_i$ gives, together with the second,
\[
 \Cov(L',X')+\tau_i h\Cov(\Gamma',X')=0,\qquad X'=V',Q' .
\]
Both signs occur and $h>0$, so the four vector covariances vanish.
All other entries were imposed directly. The old Gram matrix remains
positive definite by continuity, and the local coordinate change
remains invertible. Thus the joint state is stationary and independent
of $Y$.

\subsection{The information in the discarded directions}

Let $r'_i$ and $R_*$ denote the conditional variances of $U$ given
$Y$ and, respectively, sender $i$'s renewed state or all three
renewed states. Given $Y$, each strong sender's old state enlarged by
$U$ spans five residual directions. Indeed the list
$(B_i^0,Q_i,\mathcal L_i,N_i)$ after projection off $Y$ has an
orthonormal limit, and $N$ at sender 3 is recovered using $U$ and its
old state. The four updated coordinates and $E_i$ form another basis
of this space. In particular
\[
 r'_i=\langle E_i,C_U\rangle^2,\qquad
 \lim_{z\downarrow0}\frac{\langle E_i,C_U\rangle}{z}
   =(H_L)_{12}-\gamma\rho=\gamma(m_2+s\rho).
\]
Here we used \eqref{lift:normal} and $C_U=B+z(\alpha N+\gamma\rho L_2)+O(t)$.
By \eqref{lift:det} the limit has absolute value $\gamma$.
Let $\mathcal P'$ be orthogonal projection on all renewed coordinates.
Further regression gives $R_*/r'_i=1-\|\mathcal P'E_i\|^2$. This ratio
tends to one, since $E_*$ is orthogonal to all ten limiting coordinates
and their Gram matrix is nonsingular.

To compute the loss at order $t$, split $E_i$ into the mean $\bar E$
and its signed deviation. The inner products of $\bar E$ with
$(V',Q',L')$ are $O(t)$. For the first pair this follows from
$\mathsf P_i'=(V',Q')^\top+O(t)$ and $E_i\perp\mathsf P_i'$.
For $L'$ average $E_i\perp\mathcal L_i'$ and use $E_2-E_3=O(z)$.
By \eqref{lift:normal},
\[
 z^{-1}\Cov(\bar E,\mathbf W')\longrightarrow
 -\mathcal B_2 F+H_{L,2}^\top K=-P_0 .
\]
Removing the common coordinates from $\mathbf W'$ leaves this limit
unchanged and gives limiting Gram matrix $M_0$. The last equations of
\eqref{lift:system} make the projection of $\bar E$ onto $\mathcal C'$
its full projection. Finally $(E_2-E_3)/z\to-\Gamma_{2c}/\gamma$,
which belongs to the span of the limiting differences by
\eqref{lift:det}. Consequently
\[
 \sum_{i=2,3}\|\mathcal P'E_i\|^2
 =2\|\mathcal P'\bar E\|^2+\tfrac12\|\mathcal P'(E_2-E_3)\|^2
 =2tP_0M_0^{-1}P_0^\top+\frac{t}{2\gamma^2}\Var\Gamma_{2c}+o(t).
\]
Each squared norm is $O(t)$. Expanding $-\log(1-x)$ at zero gives
\begin{equation}\label{lift:charges}
 \sum_{i=2,3}\log(r'_i/R_*)
   =t\left(2P_0 M_0^{-1}P_0^\top+
               \frac{\Var\Gamma_{2c}}{2\gamma^2}\right)+o(t).
\end{equation}

It remains to evaluate the output variances in \eqref{eq:price}.
Let $\nu=\Var Y$ and let $\nu_i$ be the variance given sender $i$'s
old state, also conditioning on $N$ for $i=3$. This last conditioning
multiplies the variance by $r_3/(t\kappa^2)$, by the conditional
two-by-two determinant of $(Y,U)$. Since $\nu_3=v_3r_3/(t\kappa^2)$, the required
inequality is
\[
 \log(\nu_1\nu_2\nu_3/\nu^2)>\sum_{i=2,3}\log(r'_i/R_*) .
\]
The strong cross term in $\nu$ is
$2ft^{-4}\sqrt{g^2-\eta^2t^3}\cos(\delta t)$, and the weak-strong
cross term is $2aJut^{-2}+O(1)$ since $fb_2=gb_3$. Thus
\[
 t^4\nu=J^2+(2aJu-fg)t^2-fg(\Lambda+\xi^2)t^3+O(t^4).
\]
For $\nu_1$ project $Y_0=V+O(z^3)$ off $\mathbf W$. The $z^3$ term
is a multiple of the independent $N$ and the remaining error is
$O(z^4)$. Since $\ell fg=J$, this gives
\[
 \tfrac12\log\nu=H-\frac{\Lambda+\xi^2}{2J\ell}t^3+o(t^3),
 \qquad \nu_1=J^2t^{-4}\ell^2(1+O(t^2)).
\]
The identities for $u$ and the powers hold along the whole solution.

For $\nu_2,\nu_3$ subtract known variables. The exact formulas are
\begin{align*}
 -\frac tg(Y-Jt^{-2}S_2)&=\delta H_z-tA_z/g+z\xi N,\\
 \frac tf(Y-Jt^{-2}S_3+\eta N/z)&=\delta H_z+tA_z/f .
\end{align*}
Here $H_z=(1+O(t^2))B+O(t)V$ and $A_z=aT+Z_{\rm ph}+O(t)$.
Since $B\perp V,Z_{\rm ph}$, only $aT$ contributes to the
order-$t$ cross terms with $B$. The two right sides have correlations
$O(t)$ with $S_i,Q_i$. Their correlations with $\mathcal L_i$ are
$\tau_i ze/(2\gamma)+o(z)$. Since each local Gram matrix tends to
the identity, putting $c=\|e\|^2/(4\gamma^2)$ gives
\begin{align*}
 \nu_2&=g^2t^{-2}\{1+t(\Lambda+\xi^2-2aw/g-c)+o(t)\},\\
 \nu_3&=f^2t^{-2}\{1+t(\Lambda+2aw/f-c)+o(t)\}.
\end{align*}
Here $w$ and $e$ are evaluated at the limiting solution. Now
$1/f-1/g=\ell\omega$ and
$\Var\Gamma_{2c}+\|e\|^2=\Var\Gamma_2+e_1^2$. Subtracting
\eqref{lift:charges} from the logarithm on the left gives
\[
 t\{2\ell\omega(aw-\chi)-\Phi\}+o(t)>0 .
\]
Both tests in Lemma~\ref{lem:word} therefore hold. At each sufficiently
large fixed power the sum $\tfrac12\log\nu$ is achievable in closure.
Substitution of $\Lambda=-\xi^2-\ell\omega\chi$ proves
Proposition~\ref{lift:prop}.\hfill$\square$

\section{Approaching the largest correlation on one branch}
\label{sec:angular}

The gain in Proposition~\ref{lift:prop} depends on two quantities.
We want a large correlation $w$ between $T$ and $B$, and we want to
cancel the row $\mathcal Q$ in \eqref{lift:cancel}.  The first
quantity has the same interpretation as in \eqref{eq:wprice}.
Maximizing $w$ on
the branch we use leads to a singular covariance.  We retain the three
directions that disappear there by dividing their covariance by a
small parameter.  This leaves enough freedom to cancel $\mathcal Q$.

\begin{proposition}\label{ang:prop}
For each $0<\ell<1/2$ there is a sequence of regular solutions of
\eqref{lift:mark} with $\mathcal Q=0$ and
\[
 aw\longrightarrow \zeta_*=\frac{1-4\ell^2}{2\ell^2}.
\]
On the branch of~\eqref{ang:common} with $0<x<1$ and
$z_0,r_0,h_B>0$ defined below,
every positive definite stationary solution satisfies $aw\le\zeta_*$.
\end{proposition}

\subsection{The covariance left at the weak sender}

Write $\mathbf U=(D_c,\Gamma_{1c},\Gamma_{2c})^\top$ and
$\mathbf d=(d,e_1,e_2)^\top$, so that
$(D,\Gamma_1,\Gamma_2)^\top=\mathbf d B+\mathbf U$.
The vector $\mathbf U$ is orthogonal to $(V,Q,B)$.  Put
\[
 S=\Cov(\mathbf W\mid V,Q,B,\mathbf U),\qquad
 S_0=\Cov(\mathbf W\mid V,Q,B)=I-C^\top C-m^\top m ,
 \qquad v_1=\binom10 .
\]
The common coordinates $(V',Q')$ reveal $(B,Q)$.  The four new
angular coordinates reveal $(G,\mathbf U)$ since their linear map
in \eqref{lift:mark} is invertible.  Indeed, a singular map would
give them a singular covariance, contrary to stationarity.
Conditionally on $(B,Q,\mathbf U)$, the observation $G/\ell$ measures
the first entry of $(T-uV,H_0)^\top$ with gain $a$ and independent
unit noise, up to a known shift.  This pair together with
$(B,Q,\mathbf U,G)$ is independent of $V$.
The conditional covariance of the pair before observing $G$ is
therefore $S$.  Gaussian regression and the update of $\mathbf W$ give
\begin{equation}\label{ang:lyap}
 S=F^\top(S^{-1}+a^2v_1v_1^\top)^{-1}F,\qquad
 S^{-1}=F^{-1}(S^{-1}+a^2v_1v_1^\top)F^{-\top}.
\end{equation}
If $\sin\phi\ne0$, then $F^{-1}=O\operatorname{diag}(\ell,1)$ has
spectral radius less than one.  An eigenvector for an eigenvalue
of modulus one would have to lie on the second axis, which $O$ moves off
itself.  Iteration gives uniqueness in the second equation.  Since
$4\ell^6a^2=1-\ell^2$, substitution yields
\begin{equation}\label{ang:floor}
 S=4\ell^4 I,\qquad S_0\succeq 4\ell^4 I .
\end{equation}
We use this constraint only for the Gaussian update \eqref{lift:mark}.

To express $S_0$ in two parameters, write the common-coordinate
equations $\mathcal R K=C$ as
\begin{equation}\label{ang:common}
 \mathcal R
 \begin{pmatrix}w/\ell&h_B\\q/\ell&v\end{pmatrix}=CO,
 \qquad C=\begin{pmatrix}u&0\\q&v\end{pmatrix}.
\end{equation}
Take $x=w/(\ell u)$, $z_0=q/\ell$, $\beta=z_0^2/(1-x)$ and
$r_0=\sqrt{(1-x)(1+x-\beta)}$.  We work with $0<x<1$ and
$z_0,r_0,h_B>0$.  Equality of the squared Frobenius norms and of
the determinants in \eqref{ang:common} gives
\[
 w=\ell u x,\qquad h_B=u r_0,\qquad
 q=\ell z_0,\qquad v=-z_0r_0/(1-x).
\]
In this range $\sin\phi\ne0$. Otherwise the squared lengths of
the first columns in~\eqref{ang:common} would give
$u^2x^2+z_0^2=u^2+\ell^2 z_0^2$, whence $z_0^2=1-x^2$
and $r_0=0$. Thus~\eqref{ang:floor} applies for either choice of sign below.

The squared length of the first row on the left must be $u^2$, or
\[
 (u z_0\cos\theta+(1-\beta)\sin\theta)^2
       =\ell^2\sin^2\theta .
\]
For the construction, set $u z_0\cos\theta+(1-\beta)\sin\theta
=\ell\sin\theta$ and take $\sin\theta>0$.
The first row now determines $\phi$.  With
$A_0^2=(\ell-1+\beta)^2+u^2z_0^2$ and $A_0>0$ we obtain
\begin{equation}\label{ang:angles}
 \begin{aligned}
 A_0(\cos\theta,\sin\theta)&=(\ell-1+\beta,u z_0),\\
 A_0(\cos\phi,\sin\phi)&=(\beta-(1-\ell)x,-(1-\ell)r_0).
 \end{aligned}
\end{equation}
These expressions also give the second row of \eqref{ang:common}
by substitution.  The elimination is regular.  Indeed, at fixed
$x,\beta$ the norm and determinant equations first determine $h_B,v$
with nonzero pivots $2h_B$ and $u(x-1)$.  The two factors of the
squared length equation are distinct at the solution, and the chosen
factor has angular derivative $-A_0$.  The first row then fixes the
remaining rotation.  Thus the four equations have rank four in
$(h_B,v,\theta,\phi)$.

Set $\alpha_0=1-4\ell^2$ and $r=u^2x$.  The entries of $S_0$ are
\[
 \begin{aligned}
 (S_0)_{11}&=\ell^2(1-u^2x^2-(1-x)\beta),\\
 (S_0)_{12}&=\ell r_0(\beta-u^2x),\\
 (S_0)_{22}&=1-(1+x-\beta)\{u^2(1-x)+\beta\}.
 \end{aligned}
\]
Subtracting the lower bound in \eqref{ang:floor} gives
\[
 \ell^{-4}\det(S_0-4\ell^4 I)
    =-(\beta-2r+\alpha_0)(3\beta-\alpha_0-2r).
\]
If $r>\alpha_0$, the first diagonal in \eqref{ang:floor} gives
$\beta\le\alpha_0+x(\alpha_0-r)/(1-x)<\alpha_0$.  Both roots of the
last polynomial exceed $\alpha_0$, a contradiction.  Hence
$aw=r/(2\ell^2)\le\zeta_*$.  At equality $\beta=\alpha_0$ and
$S_0=4\ell^4 I$.  This identifies the point we must approach.

\subsection{Keeping the disappearing directions}

Take as the base point
\begin{equation}\label{ang:base}
 x=\alpha_0/u^2,\quad \beta=\alpha_0,\quad
 d_0=\sqrt{\frac{3(1-2\ell)}{1+2\ell}} .
\end{equation}
The constant $d_0$ will be held fixed.  Write $C_\theta=\cos\theta$
and $S_\theta=\sin\theta$.  At \eqref{ang:base},
\[
 \begin{aligned}
 (C_\theta,S_\theta)&=\frac{(1-4\ell,\sqrt{3\alpha_0})}{2(1-\ell)},
 &(\cos\phi,\sin\phi)&=\left(\frac x2,-\frac{r_0}{2\ell}\right),\\
 S_\theta d_0-C_\theta&=1,
 & S_\theta+C_\theta d_0&=d_0 .
 \end{aligned}
\]
In general set
\[
 j=\Var G=\ell^2(1+a^2(S_0)_{11}),\qquad
 N_0=\Cov(G,\mathbf W')=\ell a v_1^\top S_0 F .
\]
At the base point $j=1$ and $N_0=m$.  Thus $B'=G$ gives the desired
stationary law on the five coordinates $(\mathbf W,V,Q,B)$.
To continue it to all the coordinates we let the three residual
variances grow from zero.

Let $\varepsilon>0$ be independent of the physical parameter $z$.
Use a scalar $a_1$ near one, a column $\mathbf h\in\mathbb R^3$,
a $3\times2$ matrix $D_0$ and a symmetric $3\times3$ matrix
$\mathcal K$.  Prescribe
\begin{equation}\label{ang:scales}
 \begin{aligned}
 \mathcal R\binom{s}{p}&=\binom{a_1}{d_0},&
 \mathbf d&=\frac{(d_0,1,0)^\top-\varepsilon\mathbf h}{a_1},\\
 \Cov(\mathbf U,\mathbf W)&=\varepsilon D_0,&
 \operatorname{Gr}(\mathbf U)&=\varepsilon\mathcal K .
 \end{aligned}
\end{equation}
Then $\Cov(\mathbf U,G)=\varepsilon v_0$, where $v_0=\ell a D_0v_1$.
Let $m_1,m_2,\sigma,\tau$ vary and set
\[
 y_1=-d_0m_1,\qquad y_2=-d_0m_2+\tau,\qquad
 \rho=1+m_2+\sigma .
\]
Define rows $\mathbf b,\mathbf c=(c_1,c_2,c_3)$ and a matrix
$\mathcal D$ by
\[
 \binom{\mathbf b}{\mathbf c}
   =\mathcal R\begin{pmatrix}0&m_1&m_2\\1&y_1&y_2\end{pmatrix},
 \qquad
 \mathcal D=
 \begin{pmatrix}c_1&c_2&c_3\\0&0&-\rho\\0&1&0\end{pmatrix}
      -\mathbf d\,\mathbf b .
\]
The point of \eqref{ang:scales} is that the updated residual
$\mathbf U'=(D',\Gamma_1',\Gamma_2')^\top-\mathbf d B'$ now satisfies
\[
 B'=a_1G+\mathbf b\mathbf U,\qquad
 \mathbf U'=\varepsilon\mathbf h G+\mathcal D\mathbf U .
\]
Matching first the moments of $B'$ with $\mathbf W'$ and itself,
then those of $\mathbf U'$ with $\mathbf W',B',\mathbf U'$, gives
\begin{equation}\label{ang:system}
\begin{aligned}
 m&=a_1N_0+\varepsilon\mathbf b D_0 F,\\
 1&=a_1^2j+\varepsilon(2a_1\mathbf b v_0+
                          \mathbf b\mathcal K\mathbf b^\top),\\
 D_0&=\mathbf h N_0+\mathcal D D_0 F,\\
 0&=\mathbf h(a_1j+\varepsilon\mathbf b v_0)
              +\mathcal D(a_1v_0+\mathcal K\mathbf b^\top),\\
 \mathcal K&=\mathcal D\mathcal K\mathcal D^\top+
 \varepsilon(\mathbf h j\mathbf h^\top+
        \mathbf h v_0^\top\mathcal D^\top+\mathcal Dv_0\mathbf h^\top).
\end{aligned}
\end{equation}
We divided the last three lines by $\varepsilon$.  The resulting
eighteen scalar equations extend smoothly to zero.  We add
$\mathcal Q=0$ and two normalizations of $\mathcal K$ specified below.
At zero this system splits into three successive problems.

\subsection{Solving the equations at zero}

\paragraph{The five surviving coordinates.}
The first two lines of \eqref{ang:system} hold at
\eqref{ang:base} with $a_1=1$.  Their derivative in $(x,\beta,a_1)$
is invertible.  Take a variation in its kernel.  The five
coordinates have the same covariance before and after renewal
through first order.  Since $B'=a_1G$ at $\varepsilon=0$, the
argument of \eqref{ang:lyap} applies to $S_0$ through first order
on these five coordinates.  The solution $4\ell^4I$ is independent
of the rotation $O$.  Thus the variation of $S_0^{-1}$ satisfies
the homogeneous equation, whose only solution is zero by stability.
Entry $(1,2)$ of $S_0$ gives $d\beta=u^2\,dx$.  Entry $(1,1)$ now
gives $-\ell^2u^2\,dx=0$.  Finally the variance equation gives
$da_1=0$.

\paragraph{Cancelling the projection.}
At this solution $s=-1$, $p=d_0$ and
$\mathbf d=(d_0,1,0)^\top$.  Try $\sigma=\tau=0$.
Writing $K_i$ for row $i$ of $K$, equation $\mathcal Q=0$ becomes
\begin{equation}\label{ang:cancel}
 d_0K_2(F^2+I)+m_1(K_1-d_0K_2)F+m_2 K_1=0 .
\end{equation}
Both the solvability of this equation and the size of $m_1$ matter.
Put $b_0=1-2\ell$, $R_0=\operatorname{diag}(1,1/r_0)$ and
\[
 D_b=R_0^{-1}FR_0=\frac12
       \begin{pmatrix} x/\ell&1/\ell^2\\-r_0^2/\ell&x\end{pmatrix},
 \qquad
 P_b=(\ell x,1),\quad Q_b=b_0(1-x,-1/\ell).
\]
Indeed $r_0^2=\ell^2(4-x^2)$ and
$K_1R_0=uP_bD_b$, $d_0K_2R_0=uQ_bD_b$.
Right multiplication in \eqref{ang:cancel} by $R_0D_b^{-1}/u$
replaces $(d_0K_2,K_1,F)$ by $(Q_b,P_b,D_b)$.
The functional $b(X)=X_1-\ell xX_2$ on rows annihilates $P_b$.
Direct multiplication gives
\[
 b(Q_b)=b_0,\qquad b(P_bD_b)=-2\ell,\qquad b(Q_bD_b)=2b_0 .
\]
In particular $b((P_b-Q_b)D_b)=-2(1-\ell)\ne0$.
Since $D_b^2=\frac{1-4\ell^2}{2\ell(1-\ell)}D_b-I/\ell$,
applying $b$ and then using the second entry determines
\begin{equation}\label{ang:m}
 m_1^*=\frac{(1-2\ell)(2-5\ell)}{2(1-\ell)^2},\qquad
 m_2^*=\frac{(1-2\ell)(-3+4\ell+2\ell^2)}
              {4\ell^2(1-\ell)^2}.
\end{equation}
In particular $|m_1^*|<2$, since adding and subtracting
$(1-2\ell)(2-5\ell)$ from $4(1-\ell)^2$ gives the two positive
quantities $6-17\ell+14\ell^2$ and $2+\ell-6\ell^2$.

\paragraph{The three residual variances and their correlations.}
Keeping the first block fixed but allowing $\sigma,\tau$ to vary,
we have
\begin{equation}\label{ang:D}
 \mathcal D=
 \begin{pmatrix}
 -1&0&-\tau\\
 -S_\theta&m_1&-1-\sigma-S_\theta\tau\\
 0&1&0
 \end{pmatrix}.
\end{equation}
At \eqref{ang:m} with $\sigma=\tau=0$, its eigenvalues are $-1$
and the two nonreal roots of $X^2-m_1^*X+1$.  Choose a fixed real
matrix $J_0$ such that
$J_0^{-1}\mathcal D J_0=\operatorname{diag}(-1,R_2)$ there,
with $R_2$ a rotation through an angle different from $0$ and $\pi$
modulo $2\pi$.
The last line of \eqref{ang:system} at zero is solved by
$\mathcal K_*=J_0J_0^\top$.  Normalize by requiring
\begin{equation}\label{ang:norm}
 \widehat K=J_0^{-1}\mathcal K J_0^{-\top},\qquad
 \widehat K_{11}=1,\qquad \widehat K_{22}+\widehat K_{33}=2 .
\end{equation}

Consider the ten equations given by the last line of
\eqref{ang:system}, the two normalizations and $\mathcal Q=0$.
Their derivative in $(\mathcal K,\sigma,\tau,m_1,m_2)$ has trivial
kernel.  Indeed any variation in the kernel preserves
$\mathcal K=\mathcal D\mathcal K\mathcal D^\top$ through first order.
For a smoothly varying eigenvector $v$ of $\mathcal D^\top$ with
eigenvalue $\lambda$, the two sides evaluated on $v$ are
$v^*\mathcal K v$ and $|\lambda|^2v^*\mathcal K v$.
Since the eigenvalues are simple and $\mathcal K_*$ is positive
definite, their moduli are stationary to first order.  The real
eigenvalue starting at $-1$ therefore has zero derivative.
By \eqref{ang:D},
\[
 \det\mathcal D=-1-\sigma,\qquad
 \det(I+\mathcal D)=S_\theta\tau .
\]
The first determinant is stationary by the three moduli, and the
second by the real eigenvalue.  Thus $d\sigma=d\tau=0$.
Equation \eqref{ang:cancel} gives $dm_1=dm_2=0$.
The variation of $\widehat K$ is now a symmetric matrix invariant
under $\operatorname{diag}(-1,R_2)$.  The mixed block vanishes since
$-1$ is not an eigenvalue of $R_2$, and the planar block is scalar.
The two normalizations force both free entries to vanish.

\paragraph{The cross covariances.}
The middle equations of \eqref{ang:system} reduce to
\[
 \begin{aligned}
 \mathbf h&=-\mathcal D(\ell a D_0v_1+\mathcal K_*\mathbf b^\top),\\
 D_0-\mathcal D D_0(F-\ell a v_1 N_0)
      &=-\mathcal D\mathcal K_*\mathbf b^\top N_0 .
 \end{aligned}
\]
Here $F-\ell a v_1N_0=\operatorname{diag}(\ell,1)O^\top$
by $S_0=4\ell^4 I$.  This is the transpose of $F^{-1}$.
Its powers decay geometrically, whereas those of $\mathcal D$
are bounded.  Iterating the second equation therefore determines
$D_0$ uniquely, and the first determines $\mathbf h$.
This last block is linear and invertible.

\subsection{Regularity and the rate}

The three blocks have dimensions $3,10,9$ in this order.  The
implicit function theorem gives solutions for every sufficiently
small $\varepsilon>0$, with invertible derivative in the variables
of these blocks.  The first five coordinates have a positive
definite covariance at zero by \eqref{ang:floor}.  The Schur
complement for $\mathbf U$ is
$\varepsilon\mathcal K_*+O(\varepsilon^2)$, since its cross
covariances are $O(\varepsilon)$.  It too is positive definite.
The two independent coordinates of the common auxiliary pair
preserve this property.

We spell out how the derivative transfers to the original equations.
For fixed $\varepsilon>0$, replacing $(D,\Gamma_1,\Gamma_2)$ by
$\mathbf U$ on both sides of the covariance identity is an
invertible triangular change.  Dividing the corresponding rows of
the system by $\varepsilon$ is invertible as well.  At a solution,
derivatives of these row operations multiply zero residuals.
There were originally $28$ free variables, ten cross covariances
with $\mathbf W$, nine entries in the Gram matrix of the differences,
two angles and seven coefficients. We fixed $-s\sin\theta+p\cos\theta
=d_0$ and $y_1=-d_0m_1$.  On this set \eqref{ang:scales} gives smooth
local coordinates since $a_1\ne0$.  Restoring the four independent
directions in \eqref{ang:common} therefore gives $26$ equations in
$26$ variables.  These are the $22$ original equations, two
normalizations and two cancellation equations.  In particular the
original equations have full row rank.

For a specific choice of free variables, keep the normalizations
and freeze $m_1,m_2$ at their values at the chosen positive
$\varepsilon$.  Omit the cancellation equations in the physical
continuation.  This choice works because at zero the preceding
kernel argument still gives $d\sigma=d\tau=0$ and then
$d\widehat K=0$ when $m_1,m_2$ are fixed.  The resulting derivative
is invertible for small positive $\varepsilon$ by continuity.
Eliminating the two normalizations now leaves $22$ independent
parameters, including the four common-coordinate directions.
This proves regularity.  As $\varepsilon\downarrow0$ we have
$aw\to\alpha_0/(2\ell^2)$, proving Proposition~\ref{ang:prop}.

At each such regular solution, Proposition~\ref{lift:prop} gives
$\liminf_{P\to\infty}(\CF-H)/t^3\ge\omega aw/(2J)$ in the
normalized units.  The coding limits are taken at fixed physical
power.  Only after the high-power lower bound at fixed design do we
let the cost in \eqref{lift:price} tend to zero and then send
$\varepsilon$ to zero.  No transmitted code uses a singular state.

Returning to the original parameters multiplies the coefficient
$(g-f)/(2J^2)$ by $\sqrt{\lambda_*}$, since $J$ was scaled by
$\lambda_*$ and $t^3$ by $\lambda_*^{3/2}$.  Thus
\[
 \liminf_{P\to\infty}P^{3/4}(\CF-H)\ge A\zeta_* .
\]
This is the lower bound in \eqref{eq:fbexpand} of
Theorem~\ref{thm:coeff}.  Subtracting \eqref{eq:lfexpand} and using
$\zeta_*-\zeta_{\rm LF}=3(1-2\ell)/(2\ell)>0$ gives the strict
gain in Theorem~\ref{thm:gap}.

\section{Concluding remarks}\label{sec:end}

For $0<W<12$, do the two capacities agree for all sufficiently
large $P$? At $W=12$ the gap is $O(P^{-5/6})$. What is its first
nonzero term, if any? Estimates at finite powers and comparisons with other rate
objectives raise separate questions. We give preliminary bounds and
their outstanding checks in Appendix~\ref{sec:prelim}.

For fixed $W>12$ and $0<f<g$, does
\[
 \lim_{P\to\infty}P^{3/4}\big(\CF-H\big)=A\zeta_*\,?
\]
The construction approaches $\zeta_*$ only after taking the high-power
limit at a regular choice of parameters. An affirmative answer would
require a restriction on general codes. By~\eqref{eq:wprice} it would
suffice to prove $\limsup aw\le\zeta_*$ for near-optimal codes.
A larger projection might also force a compensating loss in
\eqref{eq:pair} or~\eqref{eq:total}.

One can test this prediction within Lemma~\ref{lem:word}. Can a
sequence of such updates, with dimensions allowed to grow with $P$,
satisfy
\[
 \limsup_{P\to\infty} P^{3/4}\big(\tfrac12\log\nu-H\big)>A\zeta_*\,?
\]
Such a sequence would disprove the proposed coefficient. An upper
bound for all one-word updates would still leave the question for
general feedback codes.

\newpage
\section*{AI statement}
The AI models GPT-6.3 Astra (OpenAI), Claude Fable 5.2 (Anthropic),
and Gemini 4 Carbon (Google) helped develop and check the proofs,
review the literature, perform numerical calculations, and draft
and revise the manuscript.
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\appendix
\section{A linear code from a quadratic on the disk}\label{sec:disk}

The next lemma converts three scalar inequalities into a causal code.
The main difficulty is finding a single time ordering in which three
isometries have the required diagonals. We construct this ordering
from Taylor coefficients at a real point of an algebraic curve.
The boundary space and its coordinate isometries are related to
the constructions in~\cite[Theorem~1.12]{AM} and~\cite{AMK}.
Here the real ordering must work for three coordinates at once.
For the use of a feedback inner code with a memoryless outer code,
compare~\cite[Definition~2]{BSW}. We check the three power limits
separately.

\begin{lemma}\label{lem:disk}
Let \(s_i\in(0,1)\), \(\sigma=\prod s_i,\ d_i>0,\ \sum d_i(1-s_i^2)=1-\sigma^2\), and put
\[
 a_i=d_i s_i,\quad c=1-\sum d_i,\quad
 V_i=c+\sigma+\sum_{j\ne i}a_j-a_i.
\]
If all \(V_i\ge0\), the following rates are achievable in the closure by codes of
the form~\eqref{eq:lf} at the stated powers
\[
 R_i=-\log s_i,\qquad P_i=\sigma^{-2}d_i^2(1-s_i^2).
\]
At most two real private coordinates per sender suffice in each
inner block.
\end{lemma}

\begin{proof}
First assume $V_i>0$ for every $i$. Relabel so that $a_3=\max_i a_i$.
We also assume that $y=s_2$ is a simple root of the polynomial
$Q(s_1,y)$ defined below. We remove both restrictions at the end.
We have $a_3>\sigma$, since the average of the \(a_i\) with weights \(1/s_i-s_i\) is
\[
 a_*=\frac{1-\sigma^2}{\sum_i(1/s_i-s_i)}>\sigma.
\]
Indeed \(2\sinh(\sum R_i)>\sum 2\sinh R_i\). Also \(c<0\), by
\(1-s_i^2<1-\sigma^2\) in the mass equation.

\smallskip\noindent\textit{The two roots live in the disk.}

The simultaneous relations are
\[
 p=c+a_1 x+a_2 y+a_3 z-\sigma xyz=0,\qquad
 p^*=cxyz+a_1 yz+a_2 xz+a_3 xy-\sigma=0.
\]
Both hold at the real point \(b=(s_1,s_2,s_3)\). Eliminate $z$ to obtain
\[
 Q(x,y)=(c+a_1x+a_2y)(cxy+a_1 y+a_2x)
            +(a_3xy-\sigma)(\sigma xy-a_3)=0.
\]
For \(A=\sigma a_3,\ B=a_1a_2,\ D=c^2+a_1^2+a_2^2-\sigma^2-a_3^2\) the coefficients in descending powers of $y$ are
\[
 A x^2+c a_2x+B,\quad c a_1(x^2+1)+D x,\quad
 B x^2+c a_2 x+A.
\]
The discriminant is \(\Delta(x)=x^2 q_1(x+x^{-1})\), where
\[
 q_1(t)=(c a_1t+D)^2-4[ABt^2+c a_2(A+B)t+(A-B)^2+c^2a_2^2].
\]
Exchange indices 1 and 2 for \(q_2\).

For \(i=1,2\), with the other indices $j,k$, direct substitution gives
\[
 q_i(2)=H_+ V_j V_k(2c-V_i),\qquad
 q_i(-2)=H_-(2c-V_j)(2c-V_k)V_i,\quad
 H_\pm=c\pm(\sum a_i-\sigma).
\]
Both are strictly negative. For \(H_+>0\) use
\(\sum d_i(1-s_i)<(1-\sigma^2)/(1+\sigma)\) and
for \(H_-<0\) use \(\sum d_i(1+s_i)>(1-\sigma^2)/(1-\sigma)\).
We also have \(q_i(s_i+1/s_i)\ge0\) because the corresponding root at $b$ is real,
even when the leading coefficient vanishes. Hence \(q_i<0\) throughout \([-2,2]\).
For a convex quadratic this follows from its endpoints, and for a concave one the
nonnegative set is an interval containing a point to the right of 2 and missing 2.

When \(|x|=1\), division by $x$ makes the two outer coefficients conjugate and the
middle one real. If those coefficients are \(\alpha,\beta,\bar\alpha\), then
\(\beta^2-4|\alpha|^2<0\) forces \(\alpha\ne0\). The negative discriminant after
division implies distinct unimodular roots in $y$ (rotate the leading coefficient
to positive real by a phase substitution). The reverse conclusion holds with $x$
and $y$ exchanged. In particular no projective fiber in $y$ over \(|x|<1\)
contains a unit $y$.

Count both projective roots with multiplicity, allowing infinity. An identically
vanishing interior fiber would in particular allow \(y=1\) and is thus excluded.
The number inside the disk is constant by continuity of the multiset of projective
roots, or the argument principle on the unit circle. It is positive at \(s_1\).

Some interior fiber has a double root, since \(\Delta(s_1)\ge0>\Delta(1)\). At
zero discriminant the nonzero homogeneous quadratic is a square up to scale.
Vanishing of the leading coefficient there would also force vanishing of the
middle coefficient, giving a double infinity, impossible since at least one root
is inside. Hence both roots must be inside. This proves the count is two
everywhere and the leading coefficient is nonzero on the closed disk. In
particular there are no exceptional poles to exclude. Define
\[
 z=\frac{c+a_1x+a_2 y}{\sigma xy-a_3}.
\]
Its denominator never vanishes on these fibers. Both polynomial relations now
hold, and on the boundary \(|z|=1\). Indeed the second linear equation in $z$ is
the conjugate reciprocal of the first up to a unit. Equivalently, the first has
coefficients \(\lambda,\mu\) with \(\mu\ne0\), and the second is
\(xy(\bar\mu+\bar\lambda z)=0\), forcing \(|\lambda|=|\mu|\).

\smallskip\noindent\textit{Scalar time from Taylor coefficients.}

Give the boundary \(|x|=1\) uniform measure and at each $x$ give its two $y$ roots
equal weights. Let $\mathcal H$ be the closure of the complex polynomials in
$x,y,z$ in $L^2$ of this measure. We show that the Taylor coefficients along the
branch through $b$ determine every function in $\mathcal H$.

Every polynomial restricts to \(h_0(x)+y h_1(x)\), with both coefficients analytic
through the closed disk. Reduce powers of $y$ by the monic quadratic. For $z$
invert its denominator in this two-dimensional algebra, whose multiplication
determinant is the product of its nonzero values on the two roots, also at a
double root. By compactness and separation of the boundary roots, the norm is
equivalent to the sum-of-squares Hardy norm of \(h_0,h_1\) on the disk. In
particular the completion still gives analytic pairs, with bounded evaluations of
all interior derivatives by the power series and Cauchy--Schwarz.

Take the local analytic branch \(y(s_1)=s_2\). All Taylor coefficients there of
\(h_0+y h_1\) vanish only on the zero vector. Indeed \(\Delta(s_1)>0>\Delta(1)\),
so \(\Delta\) has an odd-order zero in the disk. An identity \(y=-h_0/h_1\) with
nonzero \(h_1\) would give a meromorphic square root of the discriminant on the
disk by the quadratic equation and identity theorem. This is impossible at an
odd-order zero. Thus both coefficients must vanish.

The subspaces \(\mathcal H_j\) of order at least $j$ on that branch decrease from
the full space to intersection zero. Each successive quotient has dimension one by
the polynomial \((x-s_1)^j\). The involution \((Jf)(x,y,z)=\overline{f(\bar x,\bar
y,\bar z)}\), which conjugates just the coefficients of polynomials, preserves the
norm, commutes with all three multiplications and preserves the flag by reality of
the branch through $b$. Pick a real unit vector in each \(\mathcal
H_j\ominus\mathcal H_{j+1}\). These vectors form an orthonormal basis of the real
subspace fixed by conjugation. Their order gives the time order of the code. The
coordinate multiplication operators \(U_i\) are commuting real isometries by
boundary unimodularity. In this basis they are lower triangular with constant
diagonals \(s_i\), since they preserve the flag and act by their values at $b$ on
the successive quotients.

For each $i$ let \(K_i=\mathcal H\ominus U_i\mathcal H\). Its dimension is at most
two. Indeed the quotient by \(U_i\mathcal H\) is generated densely by polynomials.
Modulo \(U_i\), the other two coordinate multiplications satisfy
\[
 cI+a_j U_j+a_k U_k=0,\qquad a_i U_j U_k=\sigma I .
\]
Eliminating one variable leaves a quadratic with nonzero leading coefficient in
the other, so all polynomials on the constant vector reduce to a two-dimensional
span. This also shows both other multipliers are invertible on that quotient.

\smallskip\noindent\textit{Coding and the initial power cost.}

Write \(U_T=\prod_{i\in T}U_i,\ U=U_{123}\), with a minus sign on a set indicating its complement. A subscript $n$ on an operator denotes leading $n$ rows and columns, or $n$ rows on a seed map. These compressions multiply exactly for lower triangular operators. Let \(J_i\) be the inclusion of a real orthonormal basis for \(K_i\), \(G_i\) independent standard normal vectors of the corresponding dimensions, and take the inputs
\[
 X_i=U_{i,n}^{-1}J_{i,n}G_i+C_{i,n}Y,\qquad
 C_{i,n}=d_i(I-s_iU_{i,n}^{-1}).
\]
Each \(C_{i,n}\) is strictly lower triangular. From \(p^*=0\),
\(I-\sum C_{i,n}=\sigma U_n^{-1}\), so
\[
 Y=\sigma^{-1}\left[U_n Z+\sum_i(U_{-i}J_i)_n G_i\right].
\]
The noise term of \(X_i\) is \(d_i/\sigma\) times the compression of \((U_i-s_i
I)U_{-i}\) applied to $Z$. Each row of the latter product has squared norm at most
\(1-s_i^2\), because right multiplication by an isometry cannot increase a row
norm and \(U_i\) is a contraction with diagonal \(s_i\).
 Thus the noise consumes at most \(P_i\) at each row. For the other users' seed maps the matrices \(C_{i,n}(U_{-j}J_j)_n\) are uniformly bounded in Hilbert--Schmidt norm since \(U_{-j}\) contains \(U_i\). For sender $i$'s own seed the only apparently unbounded part is
\(U_{i,n}^{-1}(I-a_i U_{-i,n}/\sigma)J_{i,n}\). But
\[
 I-a_i U_{-i}/\sigma =
 (U_i/\sigma)(c U_{-i}+\sum_{j\ne i}a_j U_{-\{i,j\}})
\]
by \(p^*\). Hence this seed too has bounded total energy independent of $n$. The
expected average costs are at most \(P_i+O(1/n)\).

For every nonempty $T$ the whitened additive block given the other seeds has
signal maps \(U_{i,n}^{-1}J_{i,n}\) for \(i\in T\), obtained by the common
invertible output transformation. Conjugating its noise-plus-signal covariance by
\(U_{T,n}\) gives the $n$-compression of
\[
 D_T=U_T U_T^*+\sum_{i\in T} U_{T\setminus i} J_i J_i^* U_{T\setminus i}^* .
\]
The summand subspaces \(U_{T\setminus i} K_i\) lie in \(K_T=\mathcal H\ominus
U_T\mathcal H\) and span it directly. Reduce any proposed dependence modulo
\(U_i\mathcal H\), where the other factors are invertible, to kill its $i$-th
coefficient. Dimensions add by \(\mathcal H\ominus AB\mathcal H=(\mathcal H\ominus
A\mathcal H)\oplus A(\mathcal H\ominus B\mathcal H)\) for isometries $A,B$. This
direct sum need not be orthogonal. Still, $D_T$ is positive definite
on $K_T$ and equals the identity on its orthogonal complement.
Thus $D_T\ge c_T I$ for some $c_T>0$. Its $n$-compression $D_{T,n}$
has the same lower bound, and $D_{T,n}-I_n$ has rank at most six.
Hence $\log\det D_{T,n}=O(1)$. Since $\det U_{T,n}=\prod_{i\in T}s_i^n$,
the conditional mutual information is $n\sum_{i\in T}(-\log s_i)+O(1)$. This
verifies all seven subset inequalities.

For fixed large $n$ use independent outer codebooks with i.i.d. Gaussian entries
over repeated reset blocks and a small rate backoff in the memoryless MAC coding
theorem~\cite{EGK}. The ensemble average of the joint error tends to zero. The
feedback-induced energy of one sender can depend on all three codewords, so we
check it separately. Expected power averaged over uniform messages and channel
noise concentrates about its ensemble mean as the number of blocks tends to
infinity, since the random codebooks are independent across blocks and block costs
have uniformly bounded second moments for fixed $n$ by Jensen and Gaussian fourth
moments. One can fix codebooks meeting all costs up to arbitrarily small slack
with vanishing average error. A vanishing final fraction of silence absorbs the
startup and approximation costs as $n$ grows, giving the claimed limiting rates.
The seed vectors may be padded with unused coordinates.

\smallskip\noindent\textit{Ties, repeated roots, and boundary slacks.}

Keep \(s_i\) fixed. The choice \(d_i=a_*/s_i\) gives all slacks strictly positive since
\[
 \sum(s_i^{-1}-s_i)-(1-\sigma)(\sum s_i^{-1}-1)=\prod(1-s_i)>0 .
\]
Mix the given $d$ slightly toward this vector. Slacks become positive while the
mass identity is exact. Now perturb slightly on the same affine mass plane,
preserving positivity, to make the maximum unique and the root at $b$ simple.
Indeed the derivative of $Q$ in $y$ at $b$ is, up to a fixed nonzero factor and
sign, the Jacobian of \((p,p^*)\) in $y,z$. Up to this factor the derivative is
\[
 (s_2^2 d_2-\sigma^2)(1-d_3)-(s_3^2 d_3-\sigma^2)(1-d_2).
\]
This follows by eliminating $z$ with \(a_3-\sigma s_1s_2\ne0\). The displayed
polynomial is nonzero on a dense open subset of the plane, as \(d_2,d_3\) are free
and the coefficient of \(d_2\) is \(s_2^2-\sigma^2>0\). Apply this for all
permutations.
 The perturbed powers converge to the target powers. Another common vanishing silence fraction suffices since all targets are positive. No continuity of the time bases, operator inverses or finite-$n$ constants between different perturbations is required.
\end{proof}

\section{When the two larger powers coincide}\label{sec:equal}

There are two different reasons why a linear code can be optimal.
In one range the three bounds obtained by revealing one sender suffice.
In the other range we also need the bound obtained by revealing both
strong senders. Its multiplier vanishes exactly where the two formulas
meet. In this appendix $P$ denotes the common power of senders 2 and 3.

\begin{theorem}\label{thm:equal}
For $0<W\le P$ we have $\CF(W,P,P)=\CL(W,P,P)=-\log(lx)$.
Choose $0<x,l<1$ solving one of the following systems in its indicated range.

\noindent On the weak branch $2l\ge1+x$, the equations are
\begin{equation}\label{eq:weakcase}
 P=\frac{(1-x)(1+x)^2(1+lx)^2}{4x^2(l+x)^2},
 \qquad W=\frac{(1-l^2)(1+lx)^2}{l^2(l+x)^2}.
\end{equation}
\noindent On the branch $\sqrt{x}\le l\le(1+x)/2$, the three pair constraints give
\begin{equation}\label{eq:paircase}
 c=\frac{l(1-l^2x^2)}{x(1-l^2)+2l^2(1-x)},\quad
 P=\frac{c^2(1-x)}{x^2},\qquad W=\frac{c^2(1-l^2)}{l^4}.
\end{equation}

Both branches give the rates
$(-\log l,-\tfrac12\log x,-\tfrac12\log x)$.
The expressions agree at $2l=1+x$. A solution always exists and every admissible
solution gives the same sum.
\end{theorem}

\subsection{Coverage of the power range}
In~\eqref{eq:weakcase} the expression for $P$ is strictly decreasing in $x$ and
$l$, holding the other fixed. Indeed $(1-x)(1+x)^2/x^2$ decreases, as does
$(1+lx)/(l+x)$ in either variable. The function of $x$ runs from infinity to zero.
For fixed $P$ its solution $x$ decreases continuously in $l$. There is a unique
crossing $l_*$ with $2l_*=1+x$, by considering $l=1/2$ and $l=1$. Let $W_*$ be the
corresponding $W$. The interval $l_*\le l\le1$ covers every $0<W\le W_*$ by
continuity and the limit at one.

In~\eqref{eq:paircase} for fixed $l$ the function $c/x$ decreases strictly, as
differentiation gives a negative factor times
\[
 l^4 x^2-3l^2 x+l^2+x=(1-l^2)^2 x+l^2(1-x)(1-l^2 x)>0 .
\]
Thus again $x$ is continuous in $l$ at fixed $P$, unique in $(0,1)$. At the
crossing, $c=(1+x)(1+lx)/(2(l+x))$ by substitution, and both powers agree
between~\eqref{eq:weakcase} and~\eqref{eq:paircase}. For $0<l<l_*$ one has
$2l<1+x$ along~\eqref{eq:paircase}, since another crossing would contradict
uniqueness in~\eqref{eq:weakcase}. At $l=l_*$ one has $x<l^2$. For $l$ descending
to zero, $x>l^2$ eventually, since the value of $P$ at $x=l^2$ diverges there.
Stop at the largest $l_0<l_*$ with $x=l_0^2$. Throughout $[l_0,l_*]$ we have
$\sqrt{x}\le l$, so $W\le P$ by~\eqref{eq:paircase}, with equality at $l_0$.
Continuity covers $[W_*,P]$.

For the second branch put $s=(l,\sqrt x,\sqrt x)$, $\sigma=lx$ and
$d_i=\sigma\sqrt{P_i}/\sqrt{1-s_i^2}$. Then $d_i s_i^2=\sigma c$ for
each $i$ and $\sum d_i(1-s_i^2)=1-\sigma^2$. The smallest slack in
Lemma~\ref{lem:disk} occurs at a strong sender and is
\[
 \frac{lx(1-l)(1+lx)(1+x-2l)}{x(1-l^2)+2l^2(1-x)}.
\]
It is nonnegative throughout~\eqref{eq:paircase}. This proves achievability there.

\subsection{The four-state code for the weak branch}
Let $s=\sqrt{x}$ and set
\[
 \theta_1=\frac{l+z^2}{1+l z^2},\quad
 \theta_2=\frac{s-z}{1-sz},\quad
 \theta_3=\frac{s+z}{1+sz},\quad
 \Theta=\prod_i\theta_i,\quad \sigma=lx .
\]
These are real rational functions of a delay variable $z$, analytic in the closed
disk and of modulus one on the circle. Partial fractions give
\[
 1-\sigma\Theta=F_1+F_2+F_3,\qquad
 F_1=\frac{x(1-l^2)(1+lx)}{(l+x)(1+l z^2)},\qquad
 F_{2,3}=\frac{l(1-x^2)(1+lx)}{2(l+x)(1\mp s z)} .
\]
Their squared coefficient norms divided by $\sigma^2$ are exactly $(W,P,P)$ by
geometric summation.

For completeness take real minimal realizations $F_i(z)=C_i(zI-A_i)^{-1}K_i$, for
instance by using companion matrices. The three pole sets are $\{\pm i/\sqrt
l\},\{1/s\},\{-1/s\}$, all disjoint. Use
\[
 X_{it}=C_i S_{it},\qquad S_{i,t+1}=A_i S_{it}+K_i Y_t .
\]
Stack the diagonal blocks into $A$, the rows into a single row $C$, the gains into
one column $K$. The determinant lemma gives
\[
 \det(I-z(A+KC))=\det(I-zA)(1-\sum_i F_i(1/z))
              =\det(I-zA)\sigma/\Theta(z).
\]
After cancellation the polynomial has no zeros in the closed disk, so the closed
loop is stable. Its stationary noise-to-output transfer $\Theta/\sigma$ gives
white output of variance $\sigma^{-2}$. Iterating each unstable equation backward
in mean square gives $X_i=F_i(1/z)Y$ and thus the powers above. The stationary
covariance of the stack is positive definite by controllability, since the
open-loop realizations are minimal with disjoint poles and state feedback
preserves controllability.

For transmission we use the initial-state refinement of
Schalkwijk and Kailath~\cite{SK}. Stationarity serves only to bound power.
Initialize independently on uniform message grids in small real coordinate boxes,
with each possible initial outer product bounded in positive semidefinite order by
the stationary covariance. The second moment recursion preserves that bound. The
receiver can subtract the known output corrections in each recurrence. Its
resulting error in estimating the initial vector is $A_i^{-n}S_{i,n+1}$ up to
sign. Each block is similar to a scalar or a scaled rotation of modulus $b_i>1$,
so the mean squared error is $O(b_i^{-2n})$. Fixed positive backoff from $\log
b_i$ per real coordinate permits exponentially fine uniform grids with vanishing
error. If exact cardinalities are required, round coordinate counts up and trim
excess tuples. The second moment bound holds for every initial point. Thus the
closure gives $\log|\det A_i|$ for each sender, as asserted. The private waveform
is arbitrary and only the fixed linear corrections depend on earlier outputs.

\subsection{An entropy inequality with a signed coefficient}\label{sec:signed}

\begin{signedprop}
For the three-user Gaussian MAC with unit noise variance, perfect feedback
and arbitrary positive power limits $P_1,P_2,P_3$, let $R=R_1+R_2+R_3$
for any achievable rate triple. For every $\alpha\in\mathbb R$ and $\delta\ge0$
with $\alpha+2+\delta>0$,
\begin{equation}\label{eq:signed}
 2(\alpha+2+\delta)R\le\sup_K
 \left[\alpha\log V+(1+\delta)\log N+
       \log M_2+\log M_3+\delta\log Z_1\right].
\end{equation}
Here $K\succeq0$ ranges over $3\times3$ matrices with $K_{ii}\le P_i$.
For $X\sim\mathcal N(0,K)$ and $Y=X_1+X_2+X_3+Z$ with independent
standard Gaussian $Z$, put
\[
 V=\operatorname{Var}Y,\quad N=\operatorname{Var}(Y\mid X_1),\quad
 M_i=\operatorname{Var}(Y\mid X_i),\quad Z_1=\operatorname{Var}(Y\mid X_2,X_3).
\]
Singular cases use orthogonal projection.
\end{signedprop}

This inequality uses the fractional partition in the framework
of Gohari and Kramer~\cite[(104), Remark~20]{GK} with
\[
 (\lambda_{23},\lambda_{13},\lambda_{12},\lambda_1)
   =\frac{(1+\delta,1,1,\delta)}{2+\delta}.
\]
Each sender receives total weight one. After division by
$\alpha+2+\delta$, the four conditional terms carry these weights
times $\mu=(2+\delta)/(\alpha+2+\delta)$ and the total term carries
$1-\mu$. When $\mu>1$ the sign of the latter prevents direct use
of a Gaussian maximum-entropy bound. We give the argument in full.

\begin{proof}
For any input law $Q$ of finite second moment use the same channel and set
\[
 f_S(Q)=2\big[h_Q(Y\mid X_S)-h(Z)\big],\qquad
 F=\alpha f_\varnothing+(1+\delta)f_1+f_2+f_3+\delta f_{23}.
\]
Subscripts list the revealed senders. Let $F^*$ be the supremum of
$\E F(Q)$ over random laws $Q$ with $\E\int x_i^2\,dQ(x)\le P_i$.

\smallskip\noindent\emph{From a code to a mixture.}
Reveal any independent random seeds $C$ to the receiver. Take $T$
uniform on the $n$ times, independently of the code and noise, and
let $Q$ be the law of the current input triple given $(T,Y^{T-1},C)$.
It meets the averaged power limits. Given all messages and $C$, the
output entropy is $nh(Z)$ by causality. Thus Fano's inequality and the
chain rule give, along a reliable sequence,
\[
 2R=2n^{-1}h(Y^n\mid C)-2h(Z)+o(1)=\E f_\varnothing(Q)+o(1).
\]
Revealing the messages in $S$ determines their current inputs given
the past and $C$. Retaining only these inputs in place of the revealed
messages gives $2\sum_{i\notin S}R_i\le\E f_S(Q)+o(1)$.
For $S=1,2,3,23$ the sums are $R-R_1,R-R_2,R-R_3,R_1$.
Combining the four inequalities with the equality for the total,
valid for either sign of $\alpha$, gives $2(\alpha+2+\delta)R\le F^*$
in the limit.

\smallskip\noindent\emph{Existence of a maximizing mixture.}
We adapt the Gaussian extremality argument of Sula, Gastpar and
Kramer~\cite[Lemma~2 and Appendix~B]{SGK}, following Geng and
Nair~\cite{GN}, to include the singleton constraint.
Pair $Q$ with a real number $m\ge\int\|x\|^2\,dQ(x)$ and require
$\E m\le\sum_iP_i$. Taking the actual moment shows this leaves $F^*$
unchanged. The space of pairs is closed for weak convergence of laws
and ordinary convergence of $m$. Its subsets $m\le L$ are compact by
tightness and lower semicontinuity of moments. The allowed mixtures
are therefore tight by Markov's inequality and closed by the same
lower semicontinuity.

On each such compact subset, $h_Q(Y)$ is continuous. Gaussian smoothing
gives pointwise convergence of the densities and a uniform bound below
one. On $|Y|>A$ of mass $p$, comparison of the normalized tail with the
Laplace density $e^{-|y|}/2$ bounds the entropy integral there by
$-p\log p+p\log 2+\E_Q[|Y|\mathbf1_{|Y|>A}]$, uniformly small as
$A\to\infty$ by the second moment bound. Thus $\alpha f_\varnothing$
is continuous for either sign of $\alpha$. Each other $f_S$
is upper semicontinuous since $f_S=f_\varnothing-2I_Q(Y;X_S)$ and
mutual information is lower semicontinuous. Hence $F$ is upper
semicontinuous on the space of pairs. The bounds
$0\le f_S(Q)\le\log(1+3m)$ follow by conditioning on all inputs
and by the Gaussian entropy bound. This logarithmic bound is uniformly
integrable since $\E m$ is bounded. Truncation and weak compactness now
give a maximizer. Center each component, preserving $F$ and reducing
or preserving its powers.

\smallskip\noindent\emph{Averaging and passage to the limit.}
Draw i.i.d.\ laws $Q_j$ from the centered maximizer and, given them,
independent triples $X^{(j)}\sim Q_j$ with fresh channel noises.
For $b=2^k$ apply the same normalized Hadamard matrix with constant
positive first row to each user's $b$ symbols, the outputs and the
noises. Denote transformed variables by tildes. Put
\[
 \widehat Q_j=\mathcal L(\widetilde X^{(j)}\mid Q^b,\widetilde Y^{j-1}).
\]
Each $\widehat Q_j$ meets the averaged power limits by centering and
orthogonality. Each transformed noise is standard Gaussian and
independent of $Q^b$, all inputs and the preceding transformed outputs.
For every $S$,
\[
 \sum_{j=1}^b\E f_S(Q_j)
 =2\big[h(\widetilde Y^b\mid\widetilde X_S^b,Q^b)-b h(Z)\big]
 \le\sum_{j=1}^b\E f_S(\widehat Q_j).
\]
The equality uses invariance under the orthogonal transformation.
The inequality follows by the chain rule, dropping all conditioning
inputs except those of the current row. For $S=\varnothing$ this is
an equality. Thus $bF^*\le\sum_j\E F(\widehat Q_j)\le bF^*$, so in
particular $\E F(\widehat Q_1)=F^*$.

Given $Q^b$, the first row is $b^{-1/2}\sum_{j=1}^b X^{(j)}$.
Its covariance converges almost surely to $K=\E\Cov_{Q_1}(X)$ by the
strong law. For each $\epsilon>0$ and fixed $L$, the same law gives
\[
 \limsup_{b\to\infty}\frac1b\sum_{j=1}^b
 \int_{\|x\|>\epsilon\sqrt b}\|x\|^2\,dQ_j(x)
 \le \E\int_{\|x\|>L}\|x\|^2\,dQ_1(x).
\]
Letting $L\to\infty$ verifies the Lindeberg condition. Hence almost
surely $\widehat Q_1$ converges weakly to $\mathcal N(0,K)$, possibly
singular, and its second moment converges to $\operatorname{tr}K$.
Thus $\alpha f_\varnothing(\widehat Q_1)$ converges to its Gaussian
value even if $\alpha<0$. The four remaining terms have nonnegative
weights, so upper semicontinuity suffices for each. The logarithmic
moment bound gives uniform integrability as above, so
\[
 F^*=\limsup_b\E F(\widehat Q_1)
 \le\E\limsup_b F(\widehat Q_1)\le F(\mathcal N(0,K)).
\]
Since $K_{ii}\le P_i$ and the Gaussian $f_S$ are the logarithms
of the corresponding prediction variances, this proves~\eqref{eq:signed}.
\end{proof}

\subsection{The converse for the three pair constraints}\label{sec:pairconverse}

A general observation also gives an equality region away from the
two-equal-power case. Suppose $0<s_i<1$, $\sigma=\prod_i s_i$,
$\sqrt{P_i}=c\sqrt{1-s_i^2}/s_i^2$ and
$\sigma^{-1}-\sigma=\sum_i\sqrt{P_i}\sqrt{1-s_i^2}$. Then
$\CF\le-\log\sigma$. To see this, take $\delta=0$ and
$\alpha+3=(1+\sigma^2)/(\sigma c)$ in~\eqref{eq:signed}. This is admissible since
$\sigma c=(1-\sigma^2)/\sum_i(s_i^{-2}-1)<1$.
For $y_i=\Cov(X_i,Y)/\sqrt V$ we have
$\sum_i y_i=\sqrt V-1/\sqrt V\ge0$. Regression bounds the objective by
\[
 2(\alpha+3)\operatorname{arsinh}\left(\tfrac12\sum_i y_i\right)
    +\sum_i\log(1-y_i^2/P_i).
\]
This is concave on its domain. At $y_i=\sqrt{P_i}\sqrt{1-s_i^2}$
the two contributions to each partial derivative are $2/c$ and $-2/c$.
The value there is $-2(\alpha+2)\log\sigma$, proving the bound.
The parameters in~\eqref{eq:paircase} meet these hypotheses, completing
the converse on that branch. We return to unequal powers in
Corollary~\ref{cor:ray} after finishing the weak branch.

\subsection{A stationary point for the weak branch}

At full caps, for Gram matrices symmetric in users 2 and 3 set
$u=\operatorname{Var}(X_2+X_3)/4$, $t=\operatorname{Cov}(X_1,X_2)$. Then
\[
 V=1+W+4u+4t,\; N=1+4u-4t^2/W,\quad
 M=M_2=M_3=V-(2u+t)^2/P,\quad Z_1=1+W-t^2/u .
\]
Here $t^2/u$ is zero at $u=0$, since then $X_2+X_3=0$ and
symmetry makes $X_1$ uncorrelated with both strong inputs. Use
\[
 A=\frac{l+x}{l(1+lx)},\qquad u_*=\frac P{1+x},\qquad t_*=2u_*(A-1).
\]
Direct substitution gives
\begin{equation}\label{eq:stationary}
 V_*=\frac1{l^2x^2},\qquad N_*=\frac1{x^2},\qquad
 M_*=\frac1{l^2x},\qquad Z_{1*}=\frac1{l^2}.
\end{equation}
The Gram is positive definite since $0<u_*<P$ and $W-t_*^2/u_*>0$.

Write $G=\alpha\log V+(1+\delta)\log N+2\log M+\delta\log Z_1$. Set
\[
 \delta=\frac{(1+lx)(2l-1-x)}{(1+x)(2-l^2+lx)},\qquad
 \alpha=-\frac{(1+\delta)x^2+2l^2 x(1-2A/(1+x))
                  +\delta l^2(A-1)^2}{l^2 x^2}.
\]
These make $\partial_uG=\partial_t G=0$ at~\eqref{eq:stationary}. Indeed
$\partial_u G=0$ gives the second formula, and $(\partial_u-\partial_t)G=0$ gives
the first by using~\eqref{eq:weakcase} and~\eqref{eq:stationary}.

The bounds $0\le\delta\le(1-x)/(1+x)$ follow at once. With positive denominator
$D=l x(1+x)(1+lx)(2-l^2+lx)$ the numerator of $\alpha+2+\delta$ is
\[
 l^3(x^4-x^3+x^2+x-2)+l^2(3x^3-x^2)+2lx^2-2lx+4l-x^3-x^2+4x>0.
\]
Indeed the cubic-in-$l$ term is at least $-2l^3$, the next term together with
$2lx^2$ is nonnegative and $4x-2lx-x^2-x^3\ge0$.

If $x\le2/5$ then $\alpha\ge0$. Here is a finite sign check by expansion.
Substitute $l=(1+r/2)/(1+r)$ and $x=2z/(5(1+z))$ with $r,z\ge0$. The coefficients
of $500(1+r)^4(1+z)^3 D\alpha$, in ascending powers of $r$ down the rows and $z$
along the columns, are
\[
 \begin{pmatrix}
 1000&3000&2520&392\\
 4500&13500&11820&2436\\
 6750&20600&18870&4580\\
 4125&13000&12515&3408\\
 875&2900&2955&882
 \end{pmatrix}.
\]
Take endpoint limits as necessary. Whenever $\alpha\ge0$ the objective
inside the supremum in~\eqref{eq:signed} is concave in the Gram entries,
since each prediction variance is an infimum of affine functions before
taking its increasing concave logarithm. Padding the diagonal to the
caps cannot decrease any variance. Averaging under interchange of the
two strong users cannot decrease the objective. On that symmetric
full-cap slice the vanishing gradient proves global optimality.

\subsection{Negative coefficient on the total rate}

It remains to allow $\alpha<0$, hence $x>2/5$. Work with any Gaussian covariance
from~\eqref{eq:signed}, without symmetrizing or enlarging its diagonal. Write
$\sigma_Y=\sqrt V$, $y=\operatorname{Cov}(X_1,Y)/\sigma_Y$ and
$z=\operatorname{Cov}(X_2+X_3,Y)/\sigma_Y$. Then
\[
 y+z=\sigma_Y-\sigma_Y^{-1}\ge0,\qquad
 \log V=2\operatorname{arsinh}((y+z)/2).
\]
By scalar regression and the cap, $N/V\le1-y^2/W$. Also
\[
 \log(M_2/V)+\log(M_3/V)\le 2\log(1-z^2/(4P))
\]
by the concavity of $\log(1-v^2/P)$ in the normalized covariance $v$. All
logarithm arguments are positive by the independent channel noise.

Put $S=X_2+X_3$ and
\[
 B=\operatorname{Var}S-z^2
 =1+K_{11}-(\sigma_Y-z)^2
 \le 1+W-(\sigma_Y-z)^2 = B_0 .
\]
The equality follows from $S=Y-X_1-Z$ and $\operatorname{Cov}(Y,Z)=1$. Predicting
$Y$ from $S$ alone gives
\[
 \log(Z_1/V)\le h(B,z),\qquad h(B,z)=-\log(1+z^2/B).
\]
Use zero at $B=z=0$. All three estimates are exact on the positive definite
symmetric full-cap slice, since the strong difference is then uncorrelated with
$Y$ and $S$.

Take the starred values at~\eqref{eq:stationary}. We have $B_*=4P x^2/(1+x)$,
$z_*>0$ and $\sigma_{Y,*}-z_*>0$. The last fact follows from
$\sigma_{Y,*}-z_*=y_*+1/\sigma_{Y,*}$ with $t_*>0$. Put
\[
 m=\partial_B h(B_*,z_*)=\frac{(1-x)(1+x)^2}{4P x^2}.
\]

\emph{Tangent estimate.} There is a global upper bound
\[
 h(B,z)\le h_*+m(B-B_*)+h_{z*}(z-z_*)+\tfrac12m(z-z_*)^2 .
\]
Indeed $k(z)=\sup_{b>0}[h(b,z)-mb]$ is even, with $k(0)=0$. For $z>0$ the
maximizer solves $mb(b+z^2)=z^2$, so $k'(z)=mz-\sqrt{m^2 z^2+4m}$. Hence
$k(z)-mz^2/2$ is concave on the line, including its downward derivative jump at
zero. Take its tangent at $z_*$, where $B_*$ is the maximizing $b$. This proves
the estimate.

The function $\sigma_Y-z=(y+z+\sqrt{(y+z)^2+4})/2-z$ is convex. Since its value at
the starred point is positive, $B_0=1+W-(\sigma_Y-z)^2$ is globally bounded above
by its affine tangent there. This follows from the tangent inequality for the
negative square followed by the lower affine tangent for $\sigma_Y-z$. No sign
restriction on $\sigma_Y-z$ away from the starred point is needed. In the
preceding bound replace $B$ by this affine tangent.

Collect the multiples of $\log V$ in~\eqref{eq:signed}. The objective is now
bounded above by
\[
 \begin{aligned}
  &2(\alpha+3+2\delta)\operatorname{arsinh}((y+z)/2)
   +(1+\delta)\log(1-y^2/W)\\
  &\quad +2\log(1-z^2/(4P))
       +\tfrac12\delta m(z-z_*)^2+\text{an affine function of }(y,z).
 \end{aligned}
\]
The affine function comes exactly from the stated tangents. The first term is
concave on $y+z\ge0$ since $\alpha+3+2\delta>0$. The strong pair term has second
derivative at most $-1/P$. For $x\ge2/5$ we have
\[
 \delta m P\le\frac{(1-x)^2(1+x)}{4x^2}\le1.
\]

This concave upper bound agrees to first order with $G$ at~\eqref{eq:stationary}
in the new coordinates. Indeed the slice maps locally invertibly to them, with
inverse
\[
 t=(y\sigma_Y-W)/2,\qquad u=(z\sigma_Y-2t)/4.
\]
All regression inequalities are equalities on that slice and all tangents are
exact to first order at the selected point. The vanishing gradient just proved
therefore makes the point a global maximizer. Substitution in~\eqref{eq:signed}
yields $R\le-\log(lx)$, which the four-state code attains. This completes the
proof of Theorem~\ref{thm:equal}.

The transition satisfies $W_*/P=4x^2(x+3)/(1+x)^4$. As $P$ grows,
$x\downarrow0$ there and $W_*\to12$. This also explains the appearance
of the same weak power in Theorem~\ref{thm:gap}.

\subsection{Equality when all three powers grow proportionally}

The bound in Section~\ref{sec:pairconverse} also gives equality for
some triples with three distinct powers.

\begin{corollary}\label{cor:ray}
If $0<f_1\le f_2\le f_3$ and $\sqrt{f_3}<\sqrt{f_1}+\sqrt{f_2}$,
then at powers $P_i=f_i^2 P$ the two sum capacities coincide for
all sufficiently large $P$.
\end{corollary}
\begin{proof}
For $\xi>0$ set $r_i^2=(1+\sqrt{1+4f_i^2\xi^2})/2$, $s_i=1/r_i$,
$\sigma=\prod_i s_i$, $c=(\sigma^{-1}-\sigma)/\sum_i(r_i^2-1)$
and $\sqrt P=\xi c$. Since $r_i^2(r_i^2-1)=f_i^2\xi^2$,
these choices meet the hypotheses of the bound in
Section~\ref{sec:pairconverse}, so $\CF\le-\log\sigma$.
As $\xi\to\infty$, $c$ grows like a positive constant times
$\sqrt\xi$, so continuity covers all large $P$.
In Lemma~\ref{lem:disk} take $d_i=\sigma c r_i^2$. The smallest
slack, divided by $\sigma c$, equals
\[
 r_1+r_2-r_3+\frac{1+\sigma}{\sigma c}-\sum_i r_i^2
 =(\sqrt{f_1}+\sqrt{f_2}-\sqrt{f_3})\sqrt{\xi}+O(1).
\]
Indeed $(1+\sigma)/(\sigma c)=\sum_i(r_i^2-1)/(1-\sigma)$.
The slack is eventually positive and the lemma attains the bound.
\end{proof}

\section{Further questions and preliminary bounds}\label{sec:prelim}

The following calculations have had preliminary checks. We record
their predictions separately because the arguments still require
verification. None is used in Theorems~\ref{thm:gap},
\ref{thm:coeff} or~\ref{thm:equal}. In particular the asymptotic
theorems alone give no finite threshold.

\subsection{How large must the strong powers be?}

For $W=162$, take $1.0003\le r\le1000$, $f=3(1+1/r)$ and
$g=3(r+1)$. The candidate estimate for every $P\ge10^{20000}$ is
\[
 P^{3/4}D(P)>\frac{1.5(r-1)/(r+1)-0.000195}{2(f+g)}-2\cdot10^{-7}.
\]
The right side exceeds $0.0185$ at $r=2$ and $0.02405$ at
$r=2+\sqrt3$. The outstanding checks concern the size of the
neighborhood of a regular solution and the errors in the finite
Fej\'er estimate. The arithmetic at the proposed center alone does
not certify the threshold.

For $W>12$ and $0<f<g$ as in Theorem~\ref{thm:coeff}, take
$r=g/f$, $h=(1/f+1/g)/\ell_*$ and $0<\epsilon\le1$. Put
\[
 M=\max\{10^8,1/\ell_*,1/(1-2\ell_*),r,1/(r-1),1/\epsilon\}.
\]
A separate twelve-coordinate construction predicts
$P^{3/4}D(P)\ge(1-\epsilon/2) A(\zeta_*-\zeta_{\rm LF})$
for $P\ge h^2 M^{10^{25}}$. Subject to its uniform estimates,
the limit in~\eqref{eq:iter} would hold also as $P,W\to\infty$
together with $W=o(P^{6/(10^{25}+2)})$, $f=1$ and $g>1$ fixed.
The same estimates with $f=1$, $W=12+1/\log P$ and
$g=1+1/\log P$ would give
$\liminf P^{3/4}(\log P)^2D(P)\ge3/320$.
Neither conclusion follows from pointwise continuation.

\subsection{What if all powers grow?}

Let $P_i=f_i^2P$ with $0<f_1\le f_2\le f_3$. In the proof of
Corollary~\ref{cor:ray} the expression $-\log\sigma$ gives an upper
bound. For $f_i$ not all equal and satisfying the strict triangle inequality of
the corollary, the proposed set of powers where $\CL$ attains this
bound is a single interval $[P_*,\infty)$ with $P_*>0$. If
$\sqrt{f_3}\ge\sqrt{f_1}+\sqrt{f_2}$ the proposed set is empty.
The proposed necessity argument recycles one sender's posterior
error to test the three slack inequalities at maximizing rates.
Failure of contact alone gives no separation. For $f_1<f_2=f_3$
the two sums coincide even below this proposed threshold.

For $\sqrt{f_3}\ge\sqrt{f_1}+\sqrt{f_2}$ fix the amplitudes and let $P\to\infty$.
Put $J_0=\sum_i f_i$, $C_0=\tfrac12\log(1+J_0^2P)$
and define
\[
 G=\min_{g_i>0}\left\{\sum_i g_i^2/f_i:
 \prod_i g_i\ge\prod_i f_i/J_0,\quad g_i\le\sum_{j\ne i}g_j\right\}.
\]
Both capacities appear to equal $C_0-GP^{-1/3}/(2J_0)+o(P^{-1/3})$.
On the triangle boundary the proposed remainder is $O(P^{-2/3})$.
Under strict reverse inequality the unique minimizer $g$ satisfies
$g_3=g_1+g_2$ and $g_i^2/f_i=G/3+\mu\eta_i g_i$ with $\mu>0$
and $\eta=(1,1,-1)$.
Choose $c_3=0$ and $\sum\eta_i g_i c_i=0$,
$\sum\eta_i g_i c_i^2=G$, and let $V=\min_b\sum f_i(c_i-b)^2$.
The proposed next coefficient of $\CL$ at $P^{-1/2}$ is
$-\mu(G-\mu V/2)/J_0$. Its derivation requires a weighted harmonic identity and a
projection bound in addition to the triangular approximation.
The unrestricted coefficient is open.

Let $C_7$ be the largest sum of nonnegative rates satisfying
all seven regression cuts~\eqref{eq:cut} simultaneously with one
admissible Gram matrix. With the same strict
reverse inequality, a calculation using two projection amplitudes
predicts $C_7-\CF=\Omega(P^{-7/12}/\log P)$ uniformly on compact
subsets of this range. A proposed uniform version for $f_1=1$,
$f_2=L^2$, $L\ge1$, $f_3>(1+L)^2$ and $m=P^{1/3}$ gives
\[
 J_0m^2(C_7-\CF)\ge c\,\frac{\mu m^{1/4}}{L^{3/4}\log m}-C
\]
for all sufficiently large $m$, with absolute $c,C>0$. This requires
uniform control of the projection errors and gives no positive bound
when the second term dominates. At finite powers the candidate deficits are
$C_7-\CF\ge10^{-60}$ at $(1,4,9)$ and
$C_7-\CL\ge0.000013$ at $(10,40,90)$.
Neither compares the two operational sums directly.

\subsection{Unequal weights and limited feedback}

At equal powers $P$, write $R=\sum R_i$, $T=R_1+R_2$,
$d=(36P)^{1/3}$ and let $h_k$ and $h_k^{\rm LF}$ be the respective
suprema of $R+kT/d$ with unrestricted and linear feedback. Calculations
with two auxiliary words predict a gain above $0.001/\sqrt P$ at the
fixed premium $\delta=k/d$ whenever $0<\delta\le1/20$ and
$P\delta^3\ge5/4$. This includes $\delta=0.05$ for $P\ge10^4$.
At such a fixed witness the proposed exclusion from the linear region
persists with any fixed finite number of additional senders of
arbitrary positive powers, even with all rates positive. For three
senders, an approximation by finite input and feedback alphabets
would also tolerate a small fraction of arbitrary feedback errors
and a small fractional delay, both depending on the witness.

At fixed ratios $P_i=f_i^2P$ with $f_i>0$, a related calculation
predicts a gain of at least $(1-o(1))/(2J_0\sqrt P)$ in
$R+cP^{-1/3}T$ for every sufficiently large fixed $c$, where
$J_0=\sum f_i$. This leaves the unweighted comparison undecided.

Return to equal powers.
For fixed $k$ the two-word construction together with separate
linear bounds predicts
\[
 \begin{aligned}
 h_k-h_k^{\rm LF}&=(1+o(1))d^{-3/2} &&(k\ge2),\\
 \liminf d^{3/2}(h_k-h_k^{\rm LF})
 &\ge k-1-\tfrac23\sqrt{(2-k)(11-k)} &&(1\le k<2).
 \end{aligned}
\]
The second estimate is positive for $(6\sqrt{19}-17)/5<k<2$.
A sharper linear converse, if confirmed, replaces $k-1$ by
$(k-1)(3-k)$ for $1<k<2$. This would give strict gain above
the unique zero of the revised expression in $(1,2)$,
approximately $1.7791992654$.
At $k=1.9$ and $P=10^{18}/36$ the proposed gain exceeds
$1.8\cdot10^{-10}$. To measure
the loss relative to two elementary constraints put $s=\sqrt{k/2}$,
$\rho=1/(4s^3)$ and
\[
 L_k=\frac{d^2}{s}\left(\max_{0\le y\le1}
 \left\{\tfrac12\log(1+(5+4y)P)+
 \tfrac{k}{2d}\log(1+4(1-y^2)P)\right\}-h_k\right).
\]
Writing $E_k$ for the maximum inside the parentheses, the proposed
bounds are $\limsup L_k\le3/(1-4\rho)$ for $k>2$,
$\liminf L_k\ge3(1+\rho^3/4)$ for $k>2^{5/3}$ and
$\limsup d^{5/3}(E_2-h_2)\le3/2^{1/3}$.
At $k=4$ the displayed lower bound gives $3.0005179\ldots$.
A separate estimate for the even Hermite degrees of two predictors
would narrow the interval for subsequential limits of $L_4$ to
$[3.0005985,(24+6\sqrt2)/7]$. The checks concern the joint covering
condition for the two words and the simultaneous bounds on prediction
from past outputs at several noise levels. For directions $(1,b,c)$ with $0\le
c\le b\le1-\epsilon$,
a different four-cut argument predicts equality of both supports
at all sufficiently large $P$, uniformly for fixed $\epsilon>0$.

Suppose the receiver sends a common discrete report $F_j$ based on
$Y^j$ and independent coins. Senders have only the earlier reports
besides private data and public randomness. Count all timing, delays
and silence in $H_2(F^n\mid D)\le nB$, using bits, where $D$ collects
the independent public and receiver coins. At equal powers, the proposed
containment in the perfect linear-feedback region for
$P\ge(16\cdot2^B)^4$ would require $B>\tfrac14\log_2 P-4$
for any strict gain over that region.

For one bit the proposed containment is strict for $P\ge56$.
The sum alone appears to fall short at much lower powers. Let
$\beta\in(2,3)$ solve $\beta(3-\beta)^2=1$. The predicted one-bit
bound $R\le\tfrac12\log(1+3P\beta)$ for $P\ge1$ is strictly below
the perfect linear-feedback sum~\cite[Theorem~1]{SGK} for $P>P_0$,
where $P_0\simeq12.04963$ is the positive root of
$(1+3P_0\beta)^2=(1+P_0\beta(3-\beta))^3$.
The whole-region comparison below $56$ remains open.

At $P=12720$ a common alphabet of size 389 appears to suffice to gain
more than $4\cdot10^{-6}$ over perfect linear feedback in $R+\delta T$ for a suitable
$\delta\simeq0.045806$. More generally the proposed alphabet size
$\lceil7P^{3/8}\rceil$ gives a gain $\Omega(P^{-1/2})$ for some
$\delta\asymp P^{-1/4}$. In Theorem~\ref{thm:gap} with $W>12$,
the corresponding estimates for a strict sum gain are
$\tfrac14\log_2P-O(1)$ necessary and $\tfrac34\log_2P+O(1)$
sufficient. The additional steps to check are a transcript entropy
inequality and covering with quantized observations.

At low power a related question concerns $r\in\{2,3\}$ users
each within $O(P^{2+\alpha})$ of $\tfrac12\log(1+P)$, $0<\alpha\le1$.
The proposed leading feedback cost is
$\alpha(r-1)\log_2(1/P)/(2r)$ in two restricted models.
The first uses independent outer coding over blocks of independent
Gaussian seeds, with inputs affine in each sender's seed at fixed
feedback history. The second uses deterministic resets and charges
the sum of conditional block entropies. It allows either uniformly
bounded block lengths or lengths at most polynomial in $1/P$ with
per-sender energy at most $\log^{-12}(1/P)$ on every block path.
The matching lower bounds depend on these restrictions.

\newpage
\subsection{Can one observation describe the whole region?}

Return to perfect feedback. Order the senders and their positive caps by weights
$w_1\ge w_2\ge w_3\ge w_4=0$ and put
$F_w(A)=\sum_{i=1}^3 w_i H(A_i\mid A_{>i})$ on finite triples.
A proposed formula for the unrestricted support is
\[
 \sup\sum_{i=1}^3w_iR_i=
 \min_{\Psi}\ \sup_{\substack{X\ {\rm finitely\ supported}\\
                   \E X_i^2\le P_i}}
 \big\{\Psi(X)-\E\,\Psi(\mathcal L(X\mid Y))\big\},
 \qquad Y=\sum X_i+Z .
\]
The left supremum ranges over the feedback capacity region. The inner
laws on $\mathbb R^3$ can be correlated. The noise $Z$ is independent
standard normal. The functional on finite laws is
invariant under relabeling and removal of unused letters, continuous
and concave on each simplex, and additive on independent products
grouped by sender. Require $0\le\Psi\le F_w$, with $\Psi=F_w$ on
independent inputs. For $\Phi=F_w-\Psi$, changing only $A_i$ by
a local stochastic map must satisfy
\[
 \Phi(A')-\Phi(A)\le\sum_{j<i}(w_j-w_{j+1})
 I(A_{\le j};A_{>j}\mid A'_{>j}).
\]
For every joint law of $(Q,A)$ with $Q$ a common finite label require
\[
 \Psi((Q,A_1),(Q,A_2),(Q,A_3))
   =\Psi(Q,Q,Q)+\E\,\Psi(\mathcal L(A\mid Q)).
\]
The proof would require accounting for the cost of creating and
copying correlated labels and showing continuity across changes
of support. The formula imposes no bound on label size. A proposed
approximation by $b$-bit grids for each input and for the output used in both
decoding and feedback has error
$O_{w,P}(b\,2^{-2b})$, subject to a separate estimate for simulating
the quantization error.

\end{document}